\documentclass[10pt,letterpaper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Division points and arithmetic Frobenius for signed ray class fields},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer},
  pdfsubject={Explicit class field theory}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]

\newcommand{\bb}[1]{\mathbf{#1}}
\newcommand{\topic}[2]{\subsection{#2}\label{part:#1}}
\newcommand{\sub}[1]{\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}

\title[Division points and arithmetic Frobenius]{Division points and arithmetic Frobenius\\for signed ray class fields}
\author[W. Howe]{Will Howe}
\address{Will Howe}
\email{howew@purdue.edu}
\author[G. Huffman]{Grant Huffman}
\address{Grant Huffman}
\email{huffma97@purdue.edu}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\address{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author[L. Kruer]{Liam Kruer}
\address{Liam Kruer}
\email{kruerl@purdue.edu}
\date{December 14, 2026}
\subjclass[2020]{Primary 11R37. Secondary 11R20, 14K25}
\keywords{Explicit class field theory, ray class fields, arithmetic Frobenius, theta functions, division points}

\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Art}{\mathrm{Art}}
\newcommand{\cor}{\mathrm{cor}}
\newcommand{\QQ}{\mathbf Q}

\newcommand{\CC}{\mathbf C}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\OK}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\mm}{\mathfrak m}

\newcommand{\aaid}{\mathfrak a}
\newcommand{\bid}{\mathfrak b}

\newcommand{\BB}{\mathcal B}
\newcommand{\SSS}{\mathcal S}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\field}[1]{\mathrm{disc}(#1)}
\newcommand{\eph}{\varphi}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\hm}{\mathrm{Hom}}

\newcommand{\RL}{\operatorname{Re}}
\newcommand{\IL}{\operatorname{Im}}

\newcommand{\tor}{\mathbb T}
\newcommand{\ff}{\mathfrak f}
\newcommand{\nl}{\mathfrak n}
\newcommand{\Frob}{\operatorname{Fr}}
\newcommand{\Ht}{\mathcal T}
\newcommand{\cc}{\mathcal C}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\word}{\mathcal W}
\newcommand{\dd}{\mathfrak d}
\newcommand{\av}{\operatorname{av}}
\newcommand{\an}{\operatorname{Ann}}

\newcommand{\e}{\epsilon}
\newcommand{\Law}{\mathcal L}

\newcommand{\Aff}{\mathcal D}

\begin{document}
\begin{abstract}
For a fixed embedded number field \(K\), we construct a meromorphic function on a connected complex manifold with marked values indexed by signed ray classes. Each value generates the corresponding ray class field, and its conjugates form a normal basis. Ordinary means over the fibres of ideal isogenies give arithmetic Frobenius at ideals coprime to the modulus and give values at a reduced modulus at common primes. The proof uses a polynomial addition identity, a projection at the Dedekind zeta pole, and a transfer argument that supplies every ray character, including at powers of \(2\). A second theta realization characterizes the division arguments by real periods and recovers their denominator ideals from constant terms.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Fix an embedding \(K\hookrightarrow\mathbb C\) of a number field. A signed modulus is a pair \((\mathfrak m,S)\), where \(\mathfrak m\) is a nonzero integral ideal of \(\mathcal O_K\) and \(S\) is a set of real places of \(K\). Write \(K(\mathfrak m,S)\) for its ray class field and normalize the Artin map by arithmetic Frobenius. Hilbert's twelfth problem asks for analytic constructions of such fields in the spirit of the exponential and elliptic modular functions \cite{hilbert,milne-cft}. We prove the following explicit special-value statement.

\begin{theorem}\label{thm:main}
For every embedded number field \(K\) there are a connected complex manifold \(X_K\) and a meromorphic function \(f_K\) on \(X_K\), fixed for the field. Each signed modulus \((\mathfrak m,S)\) has a finite set \(\mathcal P_K(\mathfrak m,S)\) with a marking \(\iota_{\mathfrak m,S}\) into the regular locus of \(f_K\). Integral ideals prime to \(\mathfrak m\) act on this set. For every \(P\in\mathcal P_K(\mathfrak m,S)\) and every such ideal \(\mathfrak a\),
\[
 \begin{split}
 K\bigl(f_K(\iota_{\mathfrak m,S}(P))\bigr)&=K(\mathfrak m,S),\\
 \operatorname{Art}_{(\mathfrak m,S)}(\mathfrak a)\,
     f_K(\iota_{\mathfrak m,S}(P))
 &= f_K(\iota_{\mathfrak m,S}(\mathfrak a*P)).
 \end{split}
\]
The conjugates of each marked value form a normal basis. The point rule and the ideal action use only ideals, residues, signs, and units of \(K\). The analytic definition uses arithmetic in \(K\), convergent analytic operations, and fixed limits. The construction requires no choice of auxiliary number field or class-field generator.
\end{theorem}

The underlying isogeny statement uses \(A_{\mathfrak b}=(K\otimes_{\mathbb Q}\mathbb C)/\mathfrak b^{-1}\). For a point \(x\in A_{\mathfrak b}\) of annihilator \(\mathfrak m\), real signs \(\epsilon\) at \(S\), and a sufficiently divisible inverse scale \(1/\tau\), the proof constructs a value \(F_{\mathfrak b,S,\epsilon}(1,\tau,x)\). If \((\mathfrak a,\mathfrak m)=1\), then
\begin{equation}
 \operatorname{Art}_{(\mathfrak m,S)}(\mathfrak a)
       F_{\mathfrak b,S,\epsilon}(1,\tau,x)
 =\frac{1}{N\mathfrak a}\sum_{u\in A_{\mathfrak b}[\mathfrak a]}
       F_{\mathfrak b,S,\epsilon}(1,\tau/N\mathfrak a,x+u).
 \tag{A}\label{eq:intro-isogeny}
\end{equation}
The analytic operator in \eqref{eq:intro-isogeny} is defined at general complex arguments and composes under ideal multiplication. The division law at common primes is proved in Section~\ref{sec:realization}. Section~\ref{sec:periods} gives a second realization with a fixed heat period during the ideal action.

\medskip
The normal-basis calculation reduces to nonvanishing of the ray Fourier
coefficients. The prime projection identifies each coefficient, and the
transfer argument supplies a nonempty family of contributions in a common
open half-plane. The division mean then carries that calculation to the
marked points.

\clearpage
\tableofcontents

\section{Ray classes and division points}\label{sec:ground}
\topic{1}{Lattice bounds and signed ray groups}
Write $\OK=\OK_K$, $d=[K:\QQ]$, $\delta=|\field K|$, and $\norm x$ for
the maximum of the absolute values over all embeddings. Let $r_1,r_2$ count the real and complex places, and $S_*$ be the set of real places. For a fractional
ideal $J$, Minkowski's second theorem \cite{fukshansky} on the house ball gives
\[
 \lambda_1\ge (NJ)^{1/d},\qquad
 \prod_{i=1}^d\lambda_i\le(2/\pi)^{r_2}\sqrt\delta\,NJ .
\]
Indeed $(x)\subset J$ for $0\ne x\in J$, the covolume is
$2^{-r_2}\sqrt\delta\,NJ$ and the ball volume is $2^{r_1}\pi^{r_2}$.
There are $d$ independent vectors of house at most $\sqrt\delta(NJ)^{1/d}$.
Rounding in their sublattice approximates any archimedean vector by one
in any prescribed coset of $J$ with house error at most
\[
                       (d/2)\sqrt\delta(NJ)^{1/d}.                        \tag{1}
\]
The first minimum applied in an inverse ideal class gives an integral ideal
of norm at most $\sqrt\delta$ in every ordinary class.

\sub{Ray groups}
Let $G_{\mm,S}$ be the group of fractional ideals locally trivial as ideals
at the primes of the nonzero integral ideal $\mm$, modulo $(a)$ with
$a\equiv1\bmod\mm$ locally and positive at all places in $S\subseteq S_*$.
Use $G_\mm$ for $S=S_*$. Put $U=\OK^\times$, with ray subgroup
$U_{\mm,S}$. Principal ideals and approximation give the exact sequence
\[
 U\longrightarrow(\OK/\mm)^\times\times\{\pm1\}^{S}
     \longrightarrow G_{\mm,S}\longrightarrow\Cl(K)\longrightarrow1 .
\]
The middle map uses any lift of the given residues and signs. In particular,
with $h_K=|\Cl(K)|$ and $\eph(\mm)=|(\OK/\mm)^\times|$,
\[
      |G_{\mm,S}|[U:U_{\mm,S}]=h_K\,2^{|S|}\eph(\mm).                       \tag{2}
\]
We take $\eph(\OK)=1$. Use $\cc=\varprojlim_\mm G_\mm$ and its continuous
complex characters $\chi$. Each has a smallest modulus $(\ff_\chi,S_\chi)$
with norm $F_\chi=N\ff_\chi$ for its finite part. Indeed in a finite ray
group the kernels of lowering the local powers and removing signs come
from the separate factors of the middle group by approximation. Products
of such kernels give the kernel at the componentwise minimum. This is
unchanged by inflation to a common multiple.

\sub{Standard input used in the proof}
We use global class field theory \cite{milne-cft} with \emph{arithmetic} Frobenius to identify
$\cc$ with the abelian Galois group. A character takes value 0 on an integral
ideal meeting $\ff_\chi$ when used as an ideal eigenvalue. Its values on the
ray group itself are always roots of unity. No Galois group or character list
is an input to the analytic definition.
\topic{2}{Division points and their ideal classes}
For any nonzero fractional ideal $\bid$ put $L=\bid^{-1}$ and
$A_\bid=K_\CC/L$, where $K_\CC=K\otimes_\QQ\CC$. This is a split complex
torus, isomorphic to $(\CC^\times)^d$. All quotient tori are written without
choosing a basis. Its torsion is $K/L$.

\sub{Signed lifts}
For a generator $t$ of $L/\mm L$ over $\OK/\mm$, and signs $\e$ on $S$, put
\[
 c_\bid(t,\e;\mm,S)=[\alpha\bid]\in G_{\mm,S},\qquad
              \alpha\equiv t\bmod\mm L,\quad \operatorname{sgn}_S\alpha=\e .
                                                                            \tag{3}
\]
Take $0\ne\alpha\in L$. Such a lift exists by (1), targeting a diagonal of
magnitude $d\sqrt\delta(N(\mm L))^{1/d}$ with the requested signs. Local
generation makes the ideal prime to $\mm$. Two lifts have ratio positive
on $S$ and congruent to 1 at the required depths. Use the unique generator
of the zero module if $\mm=\OK$.

For $x\in K/L$, its annihilator $\mm=\an_\OK x$ has $N\mm=|\OK x|$.
The points of this annihilator are precisely the generators of
$\mm^{-1}L/L$ by the local principal ideal description. Give $x$ the class
\[
              g_\bid(x,\e;S)=c_{\mm\bid}(x,\e;\mm,S).                      \tag{4}
\]
Every class occurs with $\bid$ integral of norm at most $R=2^d\delta$.
In fact, take an integral representative $\mathfrak c$ prime to $\mm$ by
approximation, and a small $\bid$ in the ordinary class of
$\mathfrak c\mm^{-1}$. Writing $\mathfrak c=\alpha\mm\bid$ gives a point of
exact annihilator $\mm$ with the signs of $\alpha$. We use \emph{all}
presentations in the indicated range.

\sub{Ideal action before any analysis}
Reduction $\pi_\aaid:A_\bid\to A_{\aaid\bid}$ modulo $\aaid^{-1}L$ is an
isogeny of degree $N\aaid$ with kernel $A_\bid[\aaid]$. For
$\dd=\gcd(\aaid,\mm)$ we have
\[
 \an_\OK(\pi_\aaid x)=\mm/\dd,\qquad
       g_{\aaid\bid}(\pi_\aaid x,\e;S)=[\aaid/\dd]\,\bar g_\bid(x,\e;S).    \tag{5}
\]
The first equality is the ideal quotient $(\mm:\aaid)$. For the second, the
same lift gives $\alpha(\mm/\dd)\aaid\bid=(\aaid/\dd)\alpha\mm\bid$.
A bar indicates projection of classes. These maps compose for all ideals.

\sub{How many presentations lie over a given class?}
For each eligible $\bid$ in the ordinary class of $\mathfrak c\mm^{-1}$,
there are exactly $[U:U_{\mm,S}]$ pairs $(x,\e)$ above $g$. Indeed ratios of
two lifts of $g$ are a ray generator times a unit. Multiplication of one
pair by units is thus transitive, and fixing a generator and its signs gives
precisely the ray units. For all other $\bid$ the count vanishes.

This also explains why reducing the ideal to one small representative is
unnecessary. A finite list will carry every presentation with an action
that projects to (5). The function will take the same value on every member
over a class.
\section{A theta measure and the Frobenius projection}\label{sec:projection}
\topic{3}{An Euler product of measures on additive tori}
Use the two-coordinate lattice $\Lambda=J\oplus L$, where $J,\bid$ vary over
fractional ideals, $L=\bid^{-1}$. On the Laurent torus
$\tor_\Lambda=\hm_\ZZ(\Lambda,\CC^\times)$ write $X(h)$ for the monomial
at $h=(z,t)$. For a finite complex measure on the unitary torus its moment
at $h$ is $\int\eta(h)\,d\mu(\eta)$. For a family of measures let $\Ht_\aaid$
at $(J,\bid)$ push the one at $(J,\aaid\bid)$ forward by restriction.
This retains its moments on $\Lambda$ and composes by ideal multiplication.
\sub{Local data}
Use point mass $\delta_1$ at the identity. For a finite prime $\pp$ put
$Q=N\pp$. For $j\ge1$ let $D_{\pp,j}$ be the unitary characters of the
additive quotient $\Lambda/\pp^j\Lambda$, viewed inside the compact
unitary torus. For $\alpha\in L$ let $\mu_{\pp,j,\alpha}$ be uniform measure
on this finite subgroup times $\eta(0,\alpha)^{-1}$. Let $B_{\pp,j}$ average
pushforwards by the units modulo $\pp^j$ reducing to 1 modulo $\pp^{j-1}$,
acting in the last dual coordinate. At $j=1$ take all units.
For $\RL s>2$ set
\[
 \rho_\alpha(s)=\mathop{*}_{\pp}
 \left(\delta_1+\sum_{j\ge1}(Q^j-Q^{j-1})Q^{-js}
                           (1-B_{\pp,j})\mu_{\pp,j,\alpha}\right).          \tag{6}
\]
Convolution multiplies moments. The part after $\delta_1$ in a factor has
variation at most $2\sum_{j\ge1}Q^{j(1-\RL s)}$. The sum over primes is
finite by convergence of the Dedekind zeta series. Hence (6) converges
absolutely, uniformly in $\alpha$ on compact subsets in $s$.

\sub{The global average}
For $0\ne x\in K$ let
$h(x)=\sum_{v\mid\infty} n_v(\log|x|_v-d^{-1}\log|N_{K/\QQ}x|)^2$
with ordinary absolute values and local degrees $n_v$. Write $+$ for the all-positive sign vector.
Define the measure
\[
 \SSS_{J,\bid}(s)=2^{r_1}\lim_{u_0\downarrow0}
 \frac{\displaystyle
       \sum_{\substack{0\ne\alpha\in L,\ |N\alpha|N\bid=1\\
                        \operatorname{sgn}_{S_*}\alpha=+}}
                 e^{-\pi u_0 h(\alpha)}\rho_\alpha(s)}
      {\displaystyle\sum_{u\in U} e^{-\pi u_0 h(u)}}.                    \tag{7}
\]
Integrality gives $\alpha\bid=\OK$ for each numerator term, so the unsigned
shell is empty or a single translate of $U$. Its Gaussian weight relative
to the denominator is bounded near zero by Dirichlet's unit theorem \cite{milne-ant} and
the Gaussian lattice asymptotic. In a finite expansion of (6), the measures
depend on finitely many residues. Each residue and sign condition cuts
out a coset of a finite-index unit subgroup or the empty set. By Poisson
summation on the logarithmic lattice the limiting weight of a coset equals
the reciprocal index, including the finite kernels of the logarithms.
Rank zero is just finite counting. The uniform tail bound proves existence
in variation. This defines the seed without any ray group as input.
\topic{4}{The ray-character expansion}
Only the proof uses the following expansion. At $\ff=\ff_\chi$, let $E_\chi$
be the family of measures with moments
\[
 \mathbf1_{z\in\ff J}\,
 \mathbf1_{t\ \mathrm{generates}\ L/\ff L}\,
                 \chi(c_\bid(t,+;\ff,S_*)).                               \tag{8}
\]
Take zero at nongenerators without evaluating the class. These periodic
moments uniquely specify the measures by finite Fourier inversion.
Ideal restriction gives
\[
 \Ht_\aaid E_\chi=\chi(\aaid)E_\chi,\qquad
      \chi(\aaid)=0\quad\hbox{if }(\aaid,\ff_\chi)\ne1.                    \tag{9}
\]
Indeed an old $t\in L$ cannot generate in the enlarged lattice at a common
prime. Otherwise the local modules identify and the class is multiplied
by $[\aaid]$. Equality of moments determines the measures.

\sub{Calculation of the multiplicity}
In the expansion of (6) group any finite set of prime powers by its product
$\ff$. Before the local subtractions the moment is the indicator of
$z\in\ff J,\ t\equiv\alpha\bmod\ff L$ by finite duality and the Chinese
remainder theorem. Averaging (7) without the outer scalar gives on generators
the indicator of the identity ray class divided by $[U:U_{\ff,S_*}]$, with
$U_{\ff,S_*}$ the ray units. Indeed if $\beta$ represents $t$ with the given
signs and $\beta\bid=(a)$ with $a$ a ray generator, then $\beta/a$ is a
representative on the norm shell. Conversely any such representative gives that class.

This identity indicator has coefficient $1/|G_{\ff}|$ at every character.
The unit average at $\pp^j\parallel\ff$ acts by the image of the kernel of
reduction from $(\OK/\ff)^\times$ to $(\OK/(\ff/\pp))^\times$. Via positive
principal lifts this image equals the kernel on ray groups with the same
signs, by approximation. Subtraction keeps precisely the characters with
full finite conductor there. The local factors contribute
$\eph(\ff)(N\ff)^{-s}$. Combining this with (2) gives
\[
                 \SSS(s)=h_K^{-1}\sum_\chi F_\chi^{-s}E_\chi .             \tag{10}
\]

\sub{A norm controlling every lattice}
For $\RL s>5/2$, (10) converges normally in the coefficient norm
\[
             \norm{(a_\chi)}_{\wt}=\sum_\chi \sqrt{F_\chi}\,|a_\chi| .
\]
Indeed (2) bounds the count at $\ff$ by $h_K2^d N\ff$. The indicator on $J$
in (8) is the transform of a probability. On $L$, Parseval on the $F_\chi$
elements and Cauchy--Schwarz give total variation at most $\sqrt{F_\chi}$.
Thus the norm controls variation uniformly in $J,\bid$. Equation (9) gives
commuting contractions.
\topic{5}{A differential equation and the heat kernel}
Let $b=1+2^d\#\{J\subseteq\OK:1\le NJ\le 2^d\delta\}$, counting integral ideals.
Define $G$ by its initial condition and a differential equation, with all
lattice indices fixed,
\[
 G(s,0)=\SSS(s),\qquad
 \partial_vG(s,v)+\frac vb\partial_vG(s+1,v)=G(s,v).                      \tag{11}
\]
Let $G_k(s)=\partial_v^k G(s,0)$. If $R f(s)=f(s+1)$, the recursion reads
$G_0=\SSS$, $G_{k+1}=(1-kR/b)G_k$. On the mode of norm $F=F_\chi$,
$R$ acts on $F^{-s}$ by $1/F$. The factors multiplying its initial coefficient
in $G$ and $G_k$ are respectively
\[
 \left(1+\frac{v}{bF}\right)^{bF},\qquad
               p_k(F)=\prod_{j=0}^{k-1}\left(1-\frac{j}{bF}\right).        \tag{12}
\]
The first is bounded by $e^{|v|}$, yielding a unique entire solution by
normal convergence and the recursion. The second is positive for $k\le bF$
and zero for larger $k$. In particular at $h=(z,t)$ with
$\mm_0=(z)J^{-1}\ne0$, only $k\le bN\mm_0$ can contribute to its moment
by (8). This remains true after applying any of the operators in (9).

\sub{Enough orders remain}
A character of order $m$ and norm $F$ satisfies $m\le(b-1)F$ by the
ordinary class bound and the ray exact sequence. There is a multiple $k$ of
$m$ satisfying
\[
                         F\le k<F+m\le bF.                                \tag{13}
\]
This witness is used only to prove coverage. The function takes every
derivative order. Equation (11) makes the contribution finite at each marked argument.

\sub{Turning measures into analytic functions}
On $K_\mathbf R=K\otimes_\QQ\mathbf R$ put
\[
 B_0(x,y)=\sum_{a\in\OK,\ \norm a\le2d\delta}\Tr(ax)\Tr(ay),
                 \qquad B=B_0\oplus B_0 .
\]
The sum spans by (1), so the absolute trace pairing gives a positive
definite form. Extend it complex bilinearly. Write $B[h]=B(h,h)$. For
$\RL\tau>0$ the moments $a(h)$ of any measure give a heat solution
\[
 H(\tau,X)=\sum_{h\in\Lambda}a(h)e^{-\tau B[h]}X(h),\quad
       (\partial_\tau+\Delta_B)H=0,\quad \Delta_B X(h)=B[h]X(h).           \tag{14}
\]
In coordinates $\Delta_B$ uses the commuting Euler derivatives and the matrix
of $B$. Gaussian decay gives normal convergence with derivatives, even for
polynomial growth of $a(h)$. Restriction of measures is exactly the ordinary
average of (14) over the $N\aaid$ lifts on $\tor_{J\oplus\aaid^{-1}L}$ of
each $X\in\tor_\Lambda$. Finite duality kills the other monomials. This is
the operator $\Ht_\aaid$ on functions.
\topic{6}{The circular logarithm}
For derivative order $k\ge1$ set $\ell=2k$. Use circular multiplication,
meaning $T^\ell=1$, also in each of several variables. Let $[T^0]$ denote
the constant coefficient in this basis. Put $[a]_n\in\{0,\dots,n-1\}$ for
the representative modulo $n$. With the Möbius function $\mu$ define
$c_n(a)=\sum_{e\mid\gcd(a,n)}e\mu(n/e)$ and the rational linear operator
\[
 C_\ell(T^j)=
    \sum_{\substack{n\mid\ell\\n>1}}\frac1{n^2}
      \sum_{r=0}^{n-1} T^{(\ell/n)r}\sum_{u=0}^{n-1}u\,c_n(j-ru).          \tag{15}
\]
\sub{The input law is fixed once for the field}
Set $H_0=2^{10}d\delta$. Take independent uniform averages over
\[
 \begin{aligned}
 &\nu\in\{0,1\},\qquad
   \alpha\in\{\beta\in\OK:\norm\beta\le2H_0,\ |\beta-H_0|\le d\delta\},\\
 &a_{jr}\in\Aff=\{\beta\in\OK:\norm\beta\le4d\delta\}
                                                 \qquad(j,r\ge0).
 \end{aligned}
\]
The absolute value in the middle uses the given embedding. The set contains
$H_0$. The initial bit handles either real sign at the given embedding. Use
a finite rectangle of this same digit array for each $k$. Write
\[
 \begin{aligned}
 s_k&=32+d+\ell+\lceil\log_2(2\delta)\rceil,\qquad
 l_0=s_k^{14},\qquad m_0=l_0-s_k^2,\\
 D&=\ell 2^{l_0},\qquad
 U(T)=1+D^{-1}\sum_{j=0}^{\ell-1}\sum_{r=0}^{m_0-1}2^r a_{jr}T^j .
 \end{aligned}                                                            \tag{16}
\]
Here $U(T)$ denotes the input polynomial, distinct from the unit group.
At all embeddings the sum of the absolute coefficients of $U(T)-1$ is
at most $4d\delta\,2^{-s_k^2}$. At the given embedding
$|\alpha/H_0-1|\le2^{-10}$.

\sub{Analytic parameter}
Use $\word=\{|w|<2\}\setminus\{1/2+iy:y\ge0\}$. Logarithms start at zero
at $w=0$. Put $E_-=(1-T^{\ell/2})/2$ and set
\[
 A_w=\exp\!\left(C_\ell\log(1+w(U(T)-1))+
        \frac{E_-}{2}\left(\nu\log(1-2w)+\log(1+w(\alpha/H_0-1))\right)\right).
                                                                            \tag{17}
\]
The two small terms use the ordinary logarithm series. Continuing via $-i$
and $1-i$ to 1 gives $\sqrt{1-2w}=i$ there. The germ has coefficients in $K$.
\topic{7}{A polynomial addition identity}
Let $\zeta_n=e^{2\pi i/n}$. The linear rule (15) has the transform
\[
 (C_\ell P)(\zeta_\ell^x)=
   \sum_{\substack{n\mid\ell\\n>1}}\sum_{v\in(\ZZ/n)^\times}
                 \frac{[xv^{-1}]_n}{n}P(\zeta_n^v).                       \tag{18}
\]
Indeed $c_n(b)=\sum_v\zeta_n^{vb}$ by inclusion-exclusion. For a monomial,
summing over $r$ in (15) now gives $n$ at $x=uv\bmod n$ and zero elsewhere.
In particular $A_w(1)=1$.

\sub{The carries}
With $X^\ell=Y^\ell=1$ put
\[
             J_w(X,Y)=A_w(X)A_w(Y)/A_w(XY).
\]
For $X=\zeta_\ell^x,\ Y=\zeta_\ell^y$ each of the $\ell-1$ factors
$1+w(U(\zeta_n^v)-1)$ enters $J_w$ with exponent
\[
     \frac{[xv^{-1}]_n+[yv^{-1}]_n-[(x+y)v^{-1}]_n}{n}\in\{0,1\}.          \tag{19}
\]
The remaining factors are $(1-2w)^\nu$ and $1+w(\alpha/H_0-1)$ when
$x,y$ are both odd, and 1 otherwise. Evaluations separate circular arrays.
By (17) the Taylor coefficients already lie in $K$, so
\[
  J_w\in\big(K[X,Y]/(X^\ell-1,Y^\ell-1)\big)[w],\qquad
                       \deg_w J_w\le\ell+1 .                              \tag{20}
\]
Hence $J=J_1$ is obtained by formal Taylor operations through degree
$\ell+1$ and summation of the coefficients. The identity holds for every
input. It also gives $J_w(X,Y)J_w(XY,Z)=J_w(Y,Z)J_w(X,YZ)$ by cancellation.

\sub{All contributions face the same half-plane}
At $w=1$ after removing the bit factor, the absolute logarithm in each
frequency is bounded by
$2(\ell-1)4d\delta\,2^{-s_k^2}+2^{-10}$ using the logarithm series.
Consequently $A_1(\zeta_\ell^x)$ is within $1/100$ of 1 or $i$, giving
\[
                (\RL+\IL)\,A_1(\zeta_\ell^x)>0.                           \tag{21}
\]
On compact subsets of $\word$ the evaluations are uniformly bounded, by
the same estimates. The bound persists on compact paths avoiding all
zeros of the linear factors, since the exponents are real. Such zeros are
locally finite as the slopes from $U$ go to zero uniformly with $k$.

\topic{8}{The reduced addition operator and Frobenius}
Write $A=A_1$ in circular expressions. For any positive integer $a$ define
\[
   V_a(T)=\prod_{j=1}^{a-1}J(T^j,T),\qquad
       A(T)^a=V_a(T)A(T^a).                                                \tag{22}
\]
The second equality telescopes. For a prime $\pp$ of norm $Q$, omit those
dividing
\[
       d_U=2\ell H_0\alpha\det(m_{DU})\in\OK\setminus\{0\},
\]
where $m_{DU}$ is circular multiplication by $DU(T)$ in the power basis.
All $U(\zeta_n^v)$ are nonzero by (16). Outside these primes, they are
units locally since $D$ is a unit and the determinant is the product of
the $DU$ evaluations. The factors in (19) at $w=1$ are units too, and
finite Fourier inversion has unit denominator. Thus $J$ is integral and
invertible there. Every omitted prime lies over a rational prime below
\[
                    B_k=(8\ell H_0 D)^{d(\ell+3)}                         \tag{23}
\]
by the determinant bound $(2D)^\ell$ at every embedding.

\sub{The analytic rule uses one reduced monomial}
For every included prime take
\[
      Z_\pp(T)=V_Q(T^{Q^{-1}\bmod\ell})\bmod\pp .                            \tag{24}
\]
Indeed $V_Q(X)V_Q(Y)/V_Q(XY)=J(X,Y)^Q/J(X^Q,Y^Q)$ by (22). The right
side reduces to 1 by the $Q$-power map. If $C(X)C(Y)=C(XY)$ in a circular
algebra over a field and $C\ne0$, comparison makes the coefficients
pairwise orthogonal idempotents. Exactly one is 1. Read the monomial (24)
over $\QQ$ with the same exponent.

\sub{Why this is arithmetic Frobenius}
By $A^\ell=V_\ell$, Fourier inversion puts $A$ in the algebraic closure.
Every $\sigma$ over $K$ acts on its \emph{coefficients} by
$\sigma A=T^{j(\sigma)}A$, since $(\sigma A)/A$ has the same multiplicative
identity. Thus $\lambda(\sigma)=\zeta_\ell^{j(\sigma)}$ is a continuous
character. At an included prime all the roots of unity and the $\ell$-th
roots of units needed for $A$ are unramified by separable reduction.
Reducing $A(T)^Q$ gives $(\Frob_\pp A)(T^Q)$. Compare (22), cancel the
unit $A(T^Q)$ and substitute the inverse power. Reduction distinguishes
monomials, giving the exact equality
\[
                         \Frob_\pp A=Z_\pp A .                              \tag{25}
\]
\topic{9}{Projection at the Dedekind zeta pole}
Let $\bb E$ mean the exact finite averages of Subsection~\ref{part:6} for the given order.
Use the following measure family, with the circular coefficient operation
taken separately at each order,
\[
 \lim_{\sigma\downarrow1}\sum_{k\ge1}2^{-k}\bb E\,[T^0]
 \left(\prod_{\pp\nmid d_U}
   \frac{1-Q^{-\sigma}}{1-Q^{-\sigma}Z_\pp^{-1}\Ht_\pp}\right)
                \big(A_w G_k(3)\big) .                                    \tag{26}
\]
Inverses use geometric series. Denote by $H$ the heat series (14) for this
family after deleting $z=0$ by subtracting the Haar average in the first
Laurent variable. The deletion commutes with all $\Ht_\aaid$.

\sub{The product has a limit even with the missing primes}
In each frequency $T=\zeta_\ell^x$ use the weighted norm of Subsection~\ref{part:4}.
Take the maximum over frequencies. Monomials act isometrically. The local
operators are contractions with deviations from 1 of norm at most
$2Q^{-\sigma}$ by the geometric series. The product converges for real
$\sigma>1$. On the mode $\chi$, (9) and (25) express the product using the Dirichlet
series of $\chi/\lambda^x$ divided by the trivial series, both restricted
to ideals prime to $d_U\ff_\chi$. More precisely if $\pp\mid\ff_\chi$ and
$\pp\nmid d_U$, multiply this ratio by $1-Q^{-\sigma}$ for each such $\pp$.
These extra factors are absent for a match. Thus the limit is exactly
$\mathbf1_{\chi=\lambda^x}$ once the next estimate is proved.

\sub{Proof of the vanishing for a mismatch}
Use a signed modulus $(\mathfrak c,S)$ of this excluded support with powers
high enough for the quotient character. For any integral class
representative $\bid$, the ideals in the class correspond to ray-unit
orbits of nonzero $\alpha\in1+\mathfrak c\bid^{-1}$ positive on $S$,
by $\alpha\mapsto\alpha\bid$. The norm bound $X$ requires
$|N\alpha|\le X/N\bid$.

For the proof use a half-open fundamental parallelotope of the ray-unit
logarithms. Take the region with normalized logarithms as in (7) in that
parallelotope, the indicated signs and $0<|Nx|\le1$. It has positive
finite volume $V$. Its boundary lies in finitely many Lipschitz patches
of dimension $d-1$ using radial coordinate $|Nx|^{1/d}\in[0,1]$,
bounded normalized logs and complex angles. The patches include the origin.
Let $w_0$ count torsion ray units. Each orbit has $w_0$ representatives
in the region dilated to the desired norm bound.

Dilating by $(X/N\bid)^{1/d}$ and using the translated lattice of
covolume $2^{-r_2}\sqrt\delta\,N\mathfrak c/N\bid$ gives the count
\[
        \frac{V X}{w_0\,2^{-r_2}\sqrt\delta\,N\mathfrak c}
                    +O_{K,\mathfrak c,S}(X^{1-1/d}).
\]
Indeed only cells meeting the boundary contribute to the error. Each
Lipschitz patch after dilation is covered by $O(1+X^{1-1/d})$ bounded
pieces, each meeting a bounded number of cells. There are finitely many
classes. The main term is independent of class, so orthogonality removes
it for a nontrivial character. Partial summation gives a finite numerator
at 1 and a simple pole for the denominator by the same count.
\section{Coverage of the ray characters}\label{sec:coverage}
\topic{10}{The coefficient supplied by a polynomial}
Equations (12), (21) and the uniform bounds of Subsections~\ref{part:4} and \ref{part:7} dominate
(26) by a convergent series in variation, locally uniformly in $w$. Frequency
inversion takes the mean over $x\bmod\ell$. Thus before deletion of $z=0$
the measure has expansion $\sum_\chi b_\chi(w) E_\chi$ with
\[
 b_\chi(w)=\frac{F_\chi^{-3}}{h_K}
    \sum_{k=1}^{bF_\chi}2^{-k}p_k(F_\chi)\,
       \bb E\ \frac1\ell\!
         \sum_{\substack{x\bmod\ell\\\lambda^x=\chi}} A_w(\zeta_\ell^x).
                                                                            \tag{27}
\]
In particular $\sum_\chi\sqrt{F_\chi}|b_\chi(w)|$ is locally bounded,
and every sum in (27) is finite. The projection used no character as a
parameter. To prove $b_\chi(1)\ne0$ it will suffice to realize
$\lambda=\chi$ in one input of one surviving order, by (21).

\sub{Calculating the character in a useful special case}
For $1<n\mid\ell$ let $E_n=K(\zeta_n)$ and
$\Delta_n=\Gal(E_n/K)\subseteq(\ZZ/n)^\times$. Here $E_n$ denotes a field.
Suppose the polynomial has values, for $v\in(\ZZ/n)^\times$,
\[
 U(\zeta_n^v)=
 \begin{cases}
       \sigma_v u_n & v\in\Delta_n,\\
       1             & v\notin\Delta_n ,
 \end{cases}\qquad
     u_n\in E_n^\times,\quad\sigma_v(\zeta_n)=\zeta_n^v .                   \tag{28}
\]
Write $\psi_n$ for the action on an $n$-th root of $u_n$ divided by that
root over $E_n$. Put $C=(-1)^\nu\alpha/H_0$ with quadratic character
$\chi_C$ over $K$. Then for ordinary transfer of characters
\[
              \lambda=\chi_C\prod_{1<n\mid\ell}\cor_{E_n/K}\psi_n .         \tag{29}
\]
Indeed choose $r_v^n=U(\zeta_n^v)$ as in (17). At frequency $x$ this divisor
contributes $\prod_v r_v^{[xv^{-1}]_n}$ by (18). Changing roots multiplies
the array by a monomial $T^j$ because the ratio is the $x$-th power of
the ratio at 1. Its coefficient character is unchanged. For lifts $s_v$ of
$\sigma_v$, take $r_v=s_v r_1$ on $\Delta_n$ and 1 elsewhere. For $\sigma$
of cyclotomic multiplier $a$ we have on $\Delta_n$
\[
             \sigma r_v/r_{av}=\psi_n(s_{av}^{-1}\sigma s_v)^{av}.
\]
Coefficient action at $x$ applies $\sigma$ to the old evaluation at $a^{-1}x$.
The exponent $[a^{-1}xv^{-1}]_n$ cancels $av$ modulo $n$, giving the
$x$-th power of the transfer product. The bit and $\alpha$ together give
a square root of $C$ on odd frequencies. This proves (29).
\topic{11}{The transfer statement at prime powers}
Let $n=p^a>2,\ E=K(\zeta_n),\ \Delta=\Gal(E/K)$. In Subsections~\ref{part:11}--\ref{part:13} let
$S$ denote a finite set of places including infinity and all places above $p$.
Suppose primes above $S$ generate the ordinary class groups of $E$ and of
$E^C$ for every cyclic subgroup $C\le\Delta$. Write $X_b(L,S)$ for ordinary
characters over $L$ killed by $b$, unramified off $S$, written additively.
We prove
\[
 \begin{aligned}
 X_n(K,S)&=\cor_{E/K}X_n(E,S) &&(p\ne2),\\
 X_{n/2}(K,S)&\subseteq\cor_{E/K}X_n(E,S)+X_2(K,S) &&(p=2).
 \end{aligned}                                                             \tag{30}
\]
Let $C_L(S)$ be the idèle class group with the local units away from $S$ divided out. Its
quotient by $b$-th powers is finite, since powers include all sufficiently deep units at
the finite places over $S$ by Hensel, and the connected archimedean groups. Thus it is a
quotient of a finite signed ray group. The dual of this quotient is $X_b(L,S)$. Ordinary
corestriction corresponds to precomposition with extension of idèles $j:C_K(S)\to C_E(S)$.
Indeed at a good prime, cycling the Frobenius on the cosets in the transfer formula gives
one upper Frobenius per orbit, evaluating the character on the extended ideal. Equality on
good primes determines equality by Chebotarev.

It suffices to prove for $A\in C_K(S)$
\[
 \begin{array}{ll}
 j(A)\in C_E(S)^n\ \Longrightarrow A\in C_K(S)^n,&p\ne2,\\
j(A)\in C_E(S)^n,\ A\in C_K(S)^2\ \Longrightarrow A\in C_K(S)^{n/2},
                                                    &p=2,\ n\ge4.
\end{array}                                                               \tag{31}
\]
Indeed a character of the claimed exponent factors through the image of $j$ modulo $n$-th
powers, with an extra component $A\bmod C_K(S)^2$ in the second case. It extends from this
image to the whole finite product by successively adjoining generators and taking roots in
$\QQ/\ZZ$ in additive notation. The exponent bounds the resulting order. Splitting the
extended character into its two components in the dyadic case gives exactly
(30).

\sub{A cyclic calculation}

For a cyclic subgroup generated by $b$ of order $r$ in the natural action on $\mu_n$, one
has, in additive notation,
\[
 \ker(1+b+\cdots+b^{r-1})=(b-1)(\ZZ/n)                               \tag{32}
\]
unless $p=2,\ n\ge4,\ b=-1$. The trivial group is immediate, as is the case $p\nmid b-1$.
For odd $p\mid b-1$, or for $p=2,\ b\equiv1\bmod4$ nontrivial, let $s=v_p(b-1)<a$. Repeated
$p$-th powers give $r=p^{a-s}$, and the geometric sum has valuation $a-s$. For
$p=2,\ b\equiv-1\bmod4,\ b\ne-1\bmod n$, let $s=v_2(b+1)<a$. The first square has
$v_2(b^2-1)=s+1$, giving $r=2^{a-s}$ and valuation $a-1$ of the geometric sum. These are
the valuations required in (32). In particular any cocycle on a cyclic subgroup satisfying
(32) is a coboundary, and the geometric sum maps onto the invariants, by counting its
kernel.

\topic{12}{Descent of an idèle factor}
Each nontrivial cyclic subgroup $C\le\Delta$ of prime-power order is \emph{contained
in} a decomposition group over $S$. Let $C'$ be its unique maximal proper subgroup.
Otherwise all decomposition groups of $E/E^C$ over $S$, which are intersections with $C$,
would lie in $C'$. Thus the abelian extension $E^{C'}/E^C$ would split over $S$ and be
unramified elsewhere since $E/K$ is unramified off $S$. By the ideal class hypothesis and
class field theory it would be trivial, a contradiction. No equality with a decomposition
group is asserted.

\sub{A splitting argument}

Represent the hypothesis by idèles
\[
              j(A)=\lambda Y^n U,\qquad \lambda\in E^\times,
       \quad U\in\prod_{w\nmid S}\OK_w^\times
\]
where $U$ is 1 over $S$. In the dyadic case choose $A$ to be a square idèle from the
outset. For $\sigma\in\Delta$ the ratio $\sigma\lambda/\lambda$ is locally an $n$-th power
at every place over $S$ and has valuations divisible by $n$ elsewhere. Its Kummer extension
over $E$ splits over $S$, and is unramified elsewhere by separable reduction of an $n$-th
root of a unit outside residue characteristic $p$. It is trivial by the ideal class
hypothesis for $E$. Hence the ratio is a global $n$-th power.

Form the group of pairs
\[
    (\sigma,z),\qquad z^n=\sigma\lambda/\lambda,\quad z\in
E^\times,
       \qquad(\sigma,z)(\tau,t)=(\sigma\tau,z\,\sigma(t)).
\]
This extends $\Delta$ by $\mu_n$ with the natural action. It splits on every decomposition
group at $w$ over $S$. Indeed $Y_w/\sigma(Y_w)$ is a local solution with the cocycle
identity. It comes from $E$, since one global solution exists and every ratio lies in
$\mu_n\subset E$. The identities hold in $E$ by injectivity of the completion
map.

For odd $p$ the group $\Delta$ is cyclic, and (32) makes the norm onto the invariants
surjective. The $r$-th power of any lift of a generator is invariant, so one can correct it
to 1 by multiplying the lift by a root of unity. This gives a section. For $p=2$ every
cyclic subgroup has a section by the containment assertion. If $\Delta$ is noncyclic it has
the form $\langle c\rangle\times\langle b\rangle$, where $c=-1$, $1\ne b\equiv1\bmod4$.
Indeed projection to the positive cyclic factor in the unit group must have nontrivial
kernel. Take lifts $C_0,B_0$ of the correct orders from the cyclic sections. Write $C_0 B_0
C_0^{-1}=\xi B_0$, $\xi\in\mu_n$. Raising to the order of $b$ gives norm 1 for $\xi$, so
(32) gives $\xi=t^{b-1}$. Replacing $C_0$ by $t C_0$ makes the lifts commute and keeps its
square 1. This gives a section in all cases.

By Hilbert 90 the cocycle of the section is $\sigma(\gamma)/\gamma$. Thus
$\lambda=\beta\gamma^n$ for some $\beta\in K^\times$. At $w\mid v$ over $S$ we
have
\[
                 A_v/\beta=y_w^n,\qquad y_w=\gamma Y_w.                      \tag{33}
\]
Off $S$ the valuations of $A_v/\beta$ are multiples of $n$ because $E/K$ is unramified
there. For cyclic decomposition groups satisfying (32), the cocycle $\sigma(y_w)/y_w$ can
be killed by multiplying $y_w$ by a root of unity. This gives a root in $K_v$, proving the
odd case.

\topic{13}{The inversion correction at powers of two}
Suppose $p=2,\ n\ge4$. Equation (33) and the square representative of $A$ show that $\beta$
is a square locally in $E$ over $S$. Its valuations elsewhere are even. Hence
$E(\sqrt\beta)/E$ is trivial by the same splitting argument. Now $\sqrt\beta\in E$ defines
a sign character on $\Delta$.

For any $\sigma\ne1,c$ in $\Delta$, choose a decomposition group over $S$ \emph{containing}
$\sigma$. Restrict the cocycle of $y_w$ to $\langle\sigma\rangle$ and use (32) to arrange
that the corrected root is fixed by $\sigma$. Its $n/2$-th power and a ground local square
root of $A_v$ give a local square root of $\beta$ fixed by $\sigma$. The global root must
have the same property. If $\Delta$ contains $c$ and some other $b\ne1,c$, apply this to
$b,bc$ to see that the sign is trivial on $c$ too.

When $\Delta=\langle c\rangle$ and the sign is nontrivial, put $u=1+\zeta_n^{-1}$. Then
$c(u)/u=\zeta_n$, so $u^n$ is in $K$ and $u^{n/2}$ changes sign. Replace $\beta$ by $\beta
u^n$ and $y_w$ by $y_w/u$. This preserves (33) and the valuation condition outside $S$. We
have now arranged that $\beta$ is a square in $K$.

For a remaining decomposition group $\langle c\rangle\times B$ with $B$ cyclic and
positive, possibly trivial, correct $y_w$ by a root of unity to make it fixed by $B$ using
(32). Its $n/2$-th power lies in $K_v$ because its square is a square there.
Consequently
\[
        y_wc(y_w)\in K_v,\qquad
                       \big(y_wc(y_w)\big)^{n/2}=A_v/\beta.
\]
This includes the real places. At the other places of $S$ the cyclic calculation already
suffices. Outside $S$ roots of the needed valuation exist modulo the omitted units. The
local roots form an idèle since all but finitely many have valuation zero. This proves (31)
and completes (30).
\sub{Why two different corrections enter}
At $c=-1$ the kernel in (32) is the whole module but $c-1$ has image
the even residues. Restricting the test in (31) to square idèles permits a
quadratic error character in (30). Passing from $n$ to $n/2$ then permits
the two-factor norm just used. Both changes will be built into the length
$\ell=2k$ and the divisor 2, uniformly for every $k$.

\sub{The orders needed for a given character}
Write $F=F_\chi$, $a=\operatorname{ord}(\chi)$, and take $k$ as in (13)
divisible by $a$. For each odd primary order $p^j\parallel a$ select
$n=p^j$. For $2^j\parallel a$ with $j\ge2$ select $n=2^{j+1}$. All these
divide $\ell$. Reserve $n=2$ for the quadratic term, including the entire
2-primary part when its order is two. Put $s=s_k$ from (16) in the next
two sections. None of these selections enters the definition of $A_w$.

\topic{14}{A finite support for the transfer argument}
We specify an integer $W_0$ only for the proof. Include $\ell F$ as a factor. For every
selected $n>2$ consider $E_n$ and the fixed fields $E_n^D$ of cyclic subgroups $D$ of
$\Delta_n$. There are at most $2s^2$ fields in total since a cyclic subgroup has a
generator and $n\le\ell$. Each has degree at most $s^2$ and discriminant at most
$2^{2s^3}$. Indeed the polynomial of $\zeta_n$ over $K$ has conjugates of modulus one in
every embedding. The discriminant tower formula gives
\[
     |\operatorname{disc}E_n|\le\delta^\ell 2^{d\ell(\ell-1)}
.
\]
The discriminant of each subfield is bounded by this number as
well.

In any such field $B$ each ordinary class has a representative of norm at most $2^{s^3}$ by
the ideal bound (1). Their total number is at most
\[
        2^{2s^3}\zeta_B(2)
            \le 2^{2s^3}\zeta(2)^{s^2}\le 2^{3s^3}.
\]
A generating subset of at most $3s^3$ such ideals suffices. Indeed adjoining a class
outside the generated subgroup at least doubles its size. Multiply $W_0$ by the norms of
these ideals in each field. Thus $\log_2 W_0\le7s^8$. This saves the factorial cost of
taking every possible prime below a discriminant bound. The generating subset is never
computed. Only its small possible size is used.

Let $S$ consist of the archimedean places and the places over rational primes dividing
$W_0$. Any prime of $\ff_\chi$ lies over $F$, so $\chi$ is unramified off $S$. This support meets the hypotheses of (30). Apply that result to each component of $\chi$. Its conclusion gives characters $\psi_n$
of exponent dividing $n$ over $E_n$ for $n>2$, and a character $\psi$ of exponent
dividing 2 over $K$, all unramified off $S$, with
\[
             \chi=\psi\prod_{n>2}\cor_{E_n/K}\psi_n.          \tag{34}
\]
The exponent on the dyadic target is $n/2$. Using the doubled length and retaining the
quadratic term are essential to this argument. The trivial character is allowed
throughout.

\sub{One small factor for the real places}

Choose $\nu$ in the proof to give $(-1)^\nu$ the sign of $\psi$ on complex conjugation at
the designated embedding if that embedding is real. Otherwise take $\nu=0$. At each real
place require the sign of $(-1)^\nu\alpha$ to equal the corresponding value of $\psi$.
There is such an $\alpha$ among the inputs in Subsection~\ref{part:6}. Target $\pm H_0$ with the sign prescribed for $\alpha$ at
each real place and $H_0$ at each complex place. By (1) we can round to an integer with error
at most $d\sqrt\delta/2$ everywhere. Consequently $\psi_2=\psi\chi_C^{-1}$ is trivial at
all real places. Its quadratic extension is unramified away from places
over
\[
               W=2H_0\,|N_{K/\QQ}\alpha|W_0,\qquad
                               \log_2 W\le8s^8 .
\]
Here $\log_2(2H_0)\le s$ and $\norm\alpha\le2H_0$. Replacing $\psi$ by
$\chi_C\psi_2$ in (34) gives exactly the target product
(29).

\topic{15}{Realization by the fixed digit averages}
For any selected $n$, now including 2, the cyclic field $T_n$ cut out by $\psi_n$ over
$E_n$ has degree at most $n$. At primes above $W$, every unit congruent to 1 modulo $W^3$
is an $n$-th power by Hensel's lemma, since $n\mid W$. At all other finite places the
extension is unramified. The conductor-discriminant formula
gives
\[
   [T_n:\QQ]\le s^3,\qquad
   |\operatorname{disc} T_n|\le 2^{2s^4}W^{3s^3}\le 2^{26s^{11}}.
\]
By (1) there is a rational basis of integral elements of house at most $2^{13s^{11}}$. The
map $y\mapsto\sum_\tau\psi_n(\tau)^{-1}\tau(y)$ over $\Gal(T_n/E_n)$ is nonzero by
independence of the distinct automorphisms. It is nonzero on some basis element. Its value
$x$ satisfies
\[
    0\ne x\in\OK_{T_n},\qquad
    \norm x\le2^{14s^{11}},\qquad
    \omega=x^n\in\OK_{E_n},\qquad \tau x=\psi_n(\tau)x .
\]
For $n>2$, $E_n$ has no real places. For $n=2$, $\omega$ is positive at every real place by the
construction of $\psi_2$. Thus one can prescribe a conjugate-compatible vector $z$ with
$z_\rho^n\rho(\omega)=1$ at all archimedean embeddings $\rho$ of
$E_n$.

Round this vector to $c\in 2^{-s^{13}}\OK_{E_n}$ by (1). The additive error is at most $s^2
2^{s^3-s^{13}}$. Since $1/|z_\rho|\le 2^{14s^{11}}$, the relative error is at most
$2^{-3s^{13}/4}$. Hence for $u_n=\omega c^n$,
\[
       2^{n s^{13}} u_n\in\OK_{E_n},\qquad
       \norm{u_n-1}\le 2^{-s^{13}/2}.                              \tag{35}
\]
Indeed the latter error is at most $(1+2^{-3s^{13}/4})^n-1$, with $n\le s$ and $s\ge36$.
The Kummer character has not changed.

\sub{A single polynomial for all root orders}

Put $u_n=1$ for unused divisors. For $0\le j<\ell$ consider
\[
      b_j=2^{l_0}\sum_{n\mid\ell,\ n>1}
                  \operatorname{Tr}_{E_n/K}\big((u_n-1)\zeta_n^{-j}\big).
                                                                            \tag{36}
\]
All $b_j$ are integers of $K$, since $l_0=s^{14}\ge n s^{13}$. We
have
$\norm{b_j}\le2^{l_0}\ell\,2^{-s^{13}/2}<2^{m_0}$ by (35) and
$\sum_{n\mid\ell}\varphi(n)=\ell$. Expanding each trace in (36) and summing the
length-$\ell$ geometric progression shows that $1+\sum_j b_jT^j/(\ell 2^{l_0})$ satisfies (28)
simultaneously for all divisors. The distinct roots of different exact orders do not
interfere.

Every integer $b$ of $K$ of house at most $2^{m_0}$ is $\sum_{r<m_0}2^r a_r$ with $a_r\in\Aff$. Set $y_0=b,y_{m_0}=0$ and round $2^{-r}b$ to $y_r\in\OK_K$ for $0<r<m_0$. Put
$a_r=y_r-2y_{r+1}$. The rounding errors give house at most $3d\sqrt\delta/2$ except at the
last step, where the bound is $2+d\sqrt\delta/2$. Both are at most $4d\delta$. Telescoping
proves the assertion.

Thus (36) occurs for at least one finite prefix in Subsection~\ref{part:6}, and every prefix has strictly
positive probability. Equations (29) and (34) give $\lambda=\chi$ at the surviving order. At
frequency one this gives the required nonzero term in (27). The positivity argument
following (21) prevents cancellation by any other word. This proves full range without any
search in the definition of the function.
\section{The distribution on division points}\label{sec:distribution}
\topic{16}{The local Euler multiplier}
We now return to $H$ of Subsection~\ref{part:9}. We will extend its data to a distribution
on every torsion point. For any signed level, define for the \emph{proof}
\[
 \begin{aligned}
 B_\pp(\chi)&=\frac{1-Q^{-1}\chi(\pp)^{-1}}{1-Q^{-1}}
                              &&(\pp\nmid\ff_\chi),\\
 V_{\mm,S,w}(g)&=\sum_{\chi\in\widehat G_{\mm,S}}
      b_\chi(w)\chi(g)
        \prod_{\substack{\pp\mid\mm\\\pp\nmid\ff_\chi}} B_\pp(\chi).
 \end{aligned}                                                             \tag{37}
\]
No factor is zero. Subsection~\ref{part:19} will derive this multiplier from ordinary
averaging. First we implement it without using any ray class indices.

\sub{One projection per prime}
Let $P_\pp$ be projection to $z\in\pp J$, the mean over translations by
the finite dual of $J/\pp J$ in the first variable. In the second variable
use the isogeny trace of Subsection~\ref{part:5}. Set
\[
 H'=\prod_\pp\left(1+
       \frac{P_\pp}{Q-1}\lim_{j\to\infty}
          \big(\Ht_\pp^{\,j!}-\Ht_\pp^{\,j!-1}\big)\right)H .              \tag{38}
\]
For $z\ne0$ put $\nl=(z)J^{-1}$. Only primes dividing $\nl$ contribute,
and by (8) all the modes have $\ff_\chi\mid\nl$. The projections commute
with one another and with all the traces. Traces act on each mode by (9).
Their difference in (38) tends to 0 at a ramified mode and to
$1-\chi(\pp)^{-1}$ at an unramified one. It becomes constant on the
finite set for each $z$. Thus (38) gives just the local factors in (37),
even when $t$ fails to generate at the whole level $\nl$.

\sub{Control of the product}
The absolute multiplier, also before each limit, is at most
$1+2/(Q-1)\le Q^2$. The product over divisors is at most $(N\nl)^2$.
On compact sets of $w$ the initial sum of absolute coefficients in the mode
expansion is bounded by Subsection~\ref{part:10}. Consequently, after removing the heat
factor, the coefficients of all partial products are bounded by a constant
times $(N\nl)^2$. This grows at most polynomially in $z$ for fixed $J$.
Equation (14) therefore gives locally uniform convergence. The slice $z=0$
stays zero throughout.

\topic{17}{Passage to primitive lattice pairs}
For $p_\aaid:\tor_\Lambda\to\tor_{\aaid\Lambda}$ the restriction isogeny,
define
\[
 \begin{aligned}
  (V_\aaid^{\rm lat}H)_\Lambda(X)&=H_{\aaid\Lambda}(p_\aaid X),\\
  (\Pi_\aaid H)_\Lambda(X)&=(N\aaid)^{-2}
              \sum_{\eta\in\ker p_\aaid} H_\Lambda(\eta X),\\
  H^*&=\prod_\pp (1-V_\pp^{\rm lat})^{-1}(1-\Pi_\pp)H'.
 \end{aligned}                                                             \tag{39}
\]
Here $\aaid\Lambda=\aaid J\oplus\aaid L$ uses $\bid/\aaid$. The first
operation extends a series from the smaller lattice by zero, the second
projects to indices in that lattice. Use the subtraction first and a geometric
series for the inverse. Operations at different primes commute by the
intersection formula for coprime sublattices.

\sub{A single term survives}
For $z\ne0$ set
\[
   \dd=\gcd(\nl,(t)\bid),\qquad \mm=\nl/\dd ,
                            \qquad \gcd(\nl,0)=\nl.
\]
At $h=(z,t)$ the exponent $i$ survives at $\pp$ precisely when
$h\in\pp^i\Lambda\setminus\pp^{i+1}\Lambda$, so $i=v_\pp(\dd)$.
Thus the coefficient is read on $\dd\Lambda$ with first ideal
$(z)(\dd J)^{-1}=\mm$ and with $t$ a generator of $\dd L/\mm\dd L$.
For a partial product the removed ideal merely divides $\dd$, and the
bound from Subsection~\ref{part:16} still holds because the norm of the first ideal can
only decrease. The same Gaussian domination proves normal convergence.

Write $W_\Lambda(h)$ for the coefficient of $H^*$ stripped of its Gaussian.
We have proved
\[
 W_\Lambda(z,t)=V_{\mm,S_*,w}
             \big(c_{\bid/\dd}(t,+;\mm,S_*)\big)\qquad(z\ne0),              \tag{40}
\]
with $W_\Lambda(0,t)=0$. Indeed (8) now includes precisely the characters
at level $\mm$, with the class (3) reduced to each conductor. Formula (38)
on this smaller lattice inserts the factors of (37) at the residual primes.

For $h\in\aaid\Lambda$ the content on that lattice is $\dd/\aaid$, giving
$W_{\aaid\Lambda}(h)=W_\Lambda(h)$. Thus restriction of coefficients by
the normalized trace of $H_\Lambda^*$ to $\tor_{\aaid\Lambda}$ gives
$H_{\aaid\Lambda}^*$ identically in the complex variables.
\topic{18}{Algebraicity, covariance, and generation}
\begin{proposition}\label{prop:coefficients}
For every signed modulus \((\mathfrak m,S)\) and class \(g\), the value
\(V_{\mathfrak m,S,1}(g)\) in (37) lies in \(K(\mathfrak m,S)\). Its Artin
translates are the values at the translated classes and form a normal basis
of \(K(\mathfrak m,S)\) over \(K\).
\end{proposition}

\begin{proof}
Use (37) at any signed level, with $S$ again a subset of the real places.
The action of an arbitrary automorphism $\sigma$ over $K$ on the numerical
terms of (27) at $w=1$ has two parts. It acts on the coefficients of the
circular array and it moves the root of unity. Write $v$ for its cyclotomic
multiplier. Then
\[
 \sigma\big(A_1(\zeta_\ell^x)\big)
       =\lambda(\sigma)^{vx} A_1(\zeta_\ell^{vx}) .
\]
On a summand with $\lambda^x=\chi$ the prefactor is $\chi^v(\sigma)$.
Multiplication by $v$ permutes the frequencies and preserves the conductors
of the characters, including the real signs. All rational weights stay the
same. Hence
\[
 \sigma b_\chi(1)=\chi^v(\sigma)b_{\chi^v}(1),\qquad
 \sigma B_\pp(\chi)= B_\pp(\chi^v).
\]
In the last equation the character is unramified at $\pp$.

\sub{Values at one}
All sums are finite at a fixed level. Reindex the characters in (37) to get
\[
      \sigma V_{\mm,S,1}(g)=V_{\mm,S,1}(g_\sigma g),                      \tag{41}
\]
where $g_\sigma$ is the class of the restriction under arithmetic reciprocity.
All these values are algebraic by (22). The kernel of the ray quotient
fixes them, proving containment. Every Fourier coefficient in (37) is
nonzero at 1 by (21), Subsection~\ref{part:15} and $Q>1$. Therefore the square matrix
$(V_{\mm,S,1}(ag))_{a,g\in G_{\mm,S}}$ is invertible, by Fourier inversion
after inverting the row indices. This is the embedding matrix by (41).
Thus the conjugates form a normal basis. In particular
\[
                 K(V_{\mm,S,1}(g))=K(\mm,S)                                \tag{42}
\]
for every $g$, including the trivial ray group.

\sub{The starting germ at zero}
For every Taylor coefficient at $w=0$ the coefficients of the circular array
are already in $K$. In the same calculation only $x\mapsto vx$ remains.
After reindexing, every Taylor coefficient of (37) lies in $K$. Consequently
(40) gives a heat expansion with coefficients over $K$ at the initial germ.
No Galois automorphism is applied to an infinite analytic sum.
\end{proof}

\topic{19}{The ordinary distribution identity}
On $A_\bid$ for torsion $x$ of annihilator $\mm$ put
\[
 W_{\bid,S,\e}(x)=V_{\mm,S,w}(g_\bid(x,\e;S)).
\]
This is notation in the proof, with $w$ understood. We claim for every ideal
\[
  W_{\aaid\bid,S,\e}(\pi_\aaid x)
     =\frac1{N\aaid}\sum_{u\in A_\bid[\aaid]}W_{\bid,S,\e}(x+u).           \tag{43}
\]
It suffices by composition to consider the lifts in $A_\bid$ of a point
in $A_{\pp\bid}$ of annihilator $\mm$ and class $g$.

\sub{The two types of lift}
On generators in $(\pp\mm)^{-1}L/L$, reduction to
$(\pp\mm)^{-1}L/\pp^{-1}L$ has $Q$ lifts when $\pp\mid\mm$ and $Q-1$
generator lifts when $\pp\nmid\mm$. This follows by using a local basis
at $\pp$. In the latter case there is one further lift of annihilator $\mm$,
of class $[\pp]^{-1}g$ by (5).
The generator lifts distribute uniformly over the classes above $g$ under
$G_{\pp\mm,S}\to G_{\mm,S}$. Indeed ratios of generators in the same
residue fibre run through the kernel of reduction on the residue unit
groups exactly once. Its image under positive principal lifts is the
whole class kernel by (2) and approximation. All fibres have equal size.

\sub{The multiplier is forced}
Averaging over the generator lifts kills the characters that do not descend.
If $\pp\mid\mm$, each surviving coefficient in (37) is unchanged. If
$\pp\nmid\mm$, the generator mean at $\pp\mm$ is
\[
 \frac{Q V_{\mm,S,w}(g)- V_{\mm,S,w}([\pp]^{-1}g)}{Q-1},
\]
by the extra factor $B_\pp(\chi)$. Including the remaining lift gives (43).
Conversely at first appearance the factor $B$ must satisfy
$(Q-1)B+\chi(\pp)^{-1}=Q$ for the mean to work. At later appearances
the coefficient cannot change. Thus (43) determines (37) once the
coefficients at their least finite conductors are fixed.

Averaging over extensions of the real signs likewise keeps exactly the
descending characters, with unchanged coefficients. Here there is no extra
finite Euler factor. An ordinary field trace dropping a new finite prime
involves the generator mean alone.
\section{Meromorphic realization and ideal reciprocity}\label{sec:realization}
\topic{20}{A common domain for the division scales}
Only $\Lambda=\OK\oplus\OK$ is needed from now on to define the single
function. Use $\tau$ in the strip $0<\RL\tau<2$ of $\CC/2\ZZ$ with
$|\IL\tau|<\RL\tau$. Put
\[
 \theta(\tau,X)=\sum_{h\in\Lambda}e^{-\tau B[h]}X(h),\qquad
            X_a(u)=e^{2\tau B(a,u)} .
\]
Use the component containing $(0,2)$ of the interior of the simultaneous
conditions in this strip
\[
            \theta(\tau/n,\eta)\ne0\quad
                 (n\ge1,\ \eta\text{ unitary}).                            \tag{44}
\]
Call it $\Omega$. The condition uses all divisions in order to make the
scale map $\tau\mapsto\tau/m$ act inside $\Omega$ for every $m\ge1$.
Indeed the conditions on $\tau/m$ form a subset of the conditions on
$\tau$, the map is open and its image of the interval is in that interval.

\sub{Why the interval is interior}
Poisson summation at a unitary point of angle $a\bmod\Lambda^\vee$ gives
a nonzero factor times
\[
       \sum_{\lambda\in\Lambda^\vee} \exp(-n C[\lambda-a]/\tau),
\]
where $C$ is the inverse form times $\pi^2$ in dual coordinates. Subtract
the minimum from $C[\lambda-a]$, denoting the differences by
$d_\lambda\ge0$. This changes the sum by a nonzero factor.

Write $s+it=n/\tau$. Then $s>1/4$ and
$|t|/s=|\IL\tau|/\RL\tau$. The real sum $\sum e^{-sd_\lambda}$ is at
least 1. Replacing $s$ by $s+it$ changes it by at most
\[
       \frac{|t|}{s}\sum_\lambda sd_\lambda e^{-sd_\lambda}
                         \le\frac{|t|}{s}\sum_\lambda e^{-d_\lambda/8}.
\]
Here $x e^{-x}\le e^{-x/2}$ for $x\ge0$. The last sum is bounded uniformly
in the angle by compactness and Gaussian decay. Thus a fixed positive
aperture works simultaneously for every $n$, as required.

\sub{The inverse theta coefficients}
For $n=1$ define $r_\lambda(\tau)$ by
$1/\theta(\tau,X)=\sum_{\lambda\in\Lambda}r_\lambda(\tau)X(\lambda)$ near
the unitary torus. They are the normalized Haar integrals of
$\eta(-\lambda)/\theta(\tau,\eta)$. On each compact subset of $\Omega$ a
common open polyannulus around the unitary torus works by compactness.
The coefficients decay exponentially by Cauchy's inequalities.

\topic{21}{Extraction of a lattice coefficient}
For this lattice write $W(h)=W_\Lambda(h)$ as in (40). Use the holomorphic
function
\[
  D(w,\tau,X)=
       \sum_{\lambda\in\Lambda}r_\lambda e^{-\tau B[\lambda]}X(-\lambda)
                           H^*(w,\tau,XX_\lambda).                         \tag{45}
\]
The heat solution now gives a point value by the exact identity
\[
              D(w,\tau,X_a)=e^{\tau B[a]}W(a)\qquad(a\in\Lambda).          \tag{46}
\]
Indeed on expansion the coefficient of $X(h)$ is
\[
               e^{-\tau B[h]}\sum_\lambda r_\lambda W(h+\lambda).
\]
This follows by completing the square and proves absolute normal convergence
of the double series by exponential decay of $r_\lambda$, Gaussian decay in
$h$ and polynomial growth of $W$. Substitution of $X_a$ and division by
$e^{\tau B[a]}$ leave
\[
       \sum_u W(a+u)
                 \sum_\lambda r_\lambda e^{-\tau B[u-\lambda]}=W(a).
\]
The inner sum is the coefficient of $X(u)$ in $\theta/\theta$.

\sub{The first coordinate can now be fixed}
Write $E(x)(v)=e^{2B_0(x,v)}$ on $\tor_\OK$ for $x\in K_\CC$. In the
first coordinate take $E(1)$. At $\tau=1/F$ and $Fx\in\OK$ we have
$(E(1),E(x))=X_{(F,Fx)}$. If the class of $x$ in $A=A_\OK$ has annihilator
$\mm$, the content in Subsection~\ref{part:17} is
\[
                    \gcd((F),(Fx))=(F)\mm^{-1}.                            \tag{47}
\]
The equality follows locally by taking the negative part of the valuations
of $x$, including the evident case $x=0$. The residual ideal is $\mm$.
For any lift $\alpha$ of $x$ of all positive signs, $F\alpha$ gives the
class of $(F\alpha)\mm/(F)=\alpha\mm$ in (40). Consequently
\[
                W(F,Fx)=W_{\OK,S_*,+}(x\bmod\OK).
\]
This is the same for every translate $x+\lambda$ by $\lambda\in\OK$ and
every positive integer $F$ killing the point. The series (45) itself is on
a Laurent torus. We next make the expression periodic in $x$.

\topic{22}{Periodization on the base torus}
Use $w\in\word$, $\tau\in\Omega$ and $x\in A$. Put
\[
 \boxed{\displaystyle
  P_K(w,\tau,x)=
 \frac{\sum_{\lambda\in\OK}e^{-2B_0[x+\lambda]/\tau}
              D(w,\tau,(E(1),E(x+\lambda)))}
      {e^{B_0[1]/\tau}\sum_{\lambda\in\OK}e^{-B_0[x+\lambda]/\tau}} .}     \tag{48}
\]
Both sums are periodic by translation. At real positive scale and real
$x\in K_\mathbf R$ the denominator is positive.

\sub{Normal convergence}
On compact subsets after lifting $x$ locally, write $r=\RL\tau>0$ and
$u=\RL x+\lambda$ using the real form $K_\mathbf R$. The coefficient
bound for (45) gives
\[
     |D(w,\tau,(E(1),E(x+\lambda)))|
        \le C_1(1+\norm u)^{C_2}
            \exp\big((B_0[1]+B_0[u])/r\big).
\]
Indeed complete the real square in $h$ around $(1,u)/r$. The remaining
translated Gaussian sum with polynomial weights is bounded by the displayed
polynomial, by reducing the center modulo the lattice. The numerator
weight has absolute value
\[
         \exp\big(-2\RL(1/\tau)B_0[u]+O(1+\norm u)\big)
\]
with uniform constants on compact sets. Since
$2\RL(1/\tau)-1/\RL\tau>0$ throughout the strip with the indicated
angular condition, this proves normal convergence. The denominator is
easier. We have a meromorphic function on the connected product.

\sub{Stationary values}
For $F\ge1$ and $Fx=0$ in $A$, substitute (46) term by term. Each
exponential factor from (46) cancels one of the two Gaussian powers and
gives the same extra factor $e^{B_0[1]/\tau}$. By (47),
\[
             P_K(w,1/F,x)=W_{\OK,S_*,+}(x) .                              \tag{49}
\]
The denominator is nonzero at every such point. Thus the single sequence
$F=j!$ gives an eventually constant value for every torsion point, with a
common cutoff on any finite list. No limiting value at $\tau=0$ enters
(49). The use of $1/F$ is an interior analytic evaluation.
\topic{23}{Isogeny averages and real signs}
For $\xi\in\{\pm1\}^{S_*}$ put
\[
 \BB_\xi=\{\beta\in\OK\setminus\{0\}:
          \norm\beta\le2d\delta,\ \operatorname{sgn}_{S_*}\beta=\xi\}.
\]
Every such set is nonempty by (1), targeting a signed diagonal of magnitude
$d\sqrt\delta$. For integral $\bid$ consider
\[
   r_{\beta,\bid}:A\to A_\bid,\quad y\mapsto\beta y,\qquad
         \ker r_{\beta,\bid}=((\beta)\bid)^{-1}/\OK .
\]
Write $\av$ for the ordinary finite mean. Use
\[
 F_{\bid,S,\e}(w,\tau,x)=
   \av_{\xi|_S=\e}\ \av_{\beta\in\BB_\xi}\
                  \av_{r_{\beta,\bid}y=x} P_K(w,\tau,y).                   \tag{50}
\]
All coverings are finite and unramified, so the functions are meromorphic
on the indicated products with $A_\bid$. The formula uses all elements of
each finite set.

\sub{A sufficient scale}
For torsion $x$ of annihilator $\mm$, take $F$ a positive multiple of
$N\mm\,N((\beta)\bid)$ for every $\beta$ in (50). Then $Fy=0$ for all
the lifts since $N\mm\,y$ is in the kernel. By (49) the inner mean is
one of (43) over the point $x/\beta$ of $A_{(\beta)\bid}$. It equals
\[
      W_{(\beta)\bid,S_*,+}(x/\beta)=W_{\bid,S_*,\xi}(x).
\]
Multiplication of a positive lift by $\beta$ gives precisely these signs
and leaves the ideal of (4) unchanged.

As $\xi$ ranges over extensions of $\e$, the classes in (4) run uniformly
over the fibre of $G_\mm\to G_{\mm,S}$. Indeed the omitted sign factors
surject onto the kernel by the ray sequence, using elements congruent to 1
modulo $\mm$. Multiplication by such elements preserves the residue of
$x$ modulo $L$ since $x\in\mm^{-1}L$. All fibres of this group map have
the same size. By (37) the surviving coefficients are unchanged. This proves
\[
               F_{\bid,S,\e}(w,1/F,x)=W_{\bid,S,\e}(x).                    \tag{51}
\]
The calculation uses the full sign condition once at the input. No sign
generator is selected in the construction.

\topic{24}{Ideal traces and arithmetic reciprocity}
\begin{proposition}\label{prop:ideal-trace}
The ideal operators in (52) are defined at general complex arguments and
compose under multiplication. At sufficiently divisible inverse scales
they act by \eqref{eq:intro-isogeny} for coprime ideal and modulus and by
the reduced-modulus formula (54) for all nonzero integral ideals.
\end{proposition}

\begin{proof}
On the product with $A_\bid$ define the operation to the product with
$A_{\aaid\bid}$ by
\[
        (\Law_\aaid f)(w,\tau,v)=
           \frac1{N\aaid}\sum_{\pi_\aaid y=v}
                            f(w,\tau/N\aaid,y).                           \tag{52}
\]
These operations compose by ideal multiplication on general complex
arguments. Indeed the two inverse image sums enumerate each point of the
composite fibre exactly once. At the next step use the new target torus.
Repeatedly averaging over the same subgroup on one torus would give an
idempotent, losing the prime powers. By
$r_{\beta,\aaid\bid}=\pi_\aaid r_{\beta,\bid}$ we have
\[
 \Law_\aaid F_{\bid,S,\e}(w,\tau,v)=
                 F_{\aaid\bid,S,\e}(w,\tau/N\aaid,v).                      \tag{53}
\]

\sub{Specializing the operator}
Take the sufficient scale $\tau=1/F$ of Subsection~\ref{part:23} for $\bid$ and $x$.
The point $v=\pi_\aaid x$ has annihilator $\mm/\dd$ for
$\dd=\gcd(\aaid,\mm)$. The new scale in (53) suffices since
$N((\beta)\aaid\bid)=N\aaid\,N((\beta)\bid)$. Thus by (5) and (51)
\[
 \frac1{N\aaid}\sum_{u\in A_\bid[\aaid]}
        F_{\bid,S,\e}(w,\tau/N\aaid,x+u)
      =V_{\mm/\dd,S,w}([\aaid/\dd]\,\bar g).                               \tag{54}
\]
If $\dd=\OK$ and $w=1$, (41) identifies this with
$\Art_{(\mm,S)}(\aaid)F_{\bid,S,\e}(1,\tau,x)$. This proves (A), including
its arithmetic direction. For a common prime (54) is a lower-level formula.
It assigns no Frobenius at a ramified place.

\sub{Where the arithmetic enters}
Equation (53) alone holds for any initial function. The content of the
theorem is that the value on its right is the arithmetic conjugate in (A).
This uses the polynomial law (20) for the actual Frobenius action, (26) for
the matching, (30)--(36) for full range and (38)--(43) for the distribution
across all lifts. In particular all these claims concern the same analytic
function for every ideal and real sign set.
\end{proof}

\topic{25}{A single meromorphic function}
Let $\mathcal B$ be the integral ideals of norm at most $R$ from Subsection~\ref{part:2}.
For this section write $M$ for the least common multiple of
\[
           2^{|S_*|}|\BB_\xi| N((\beta)\bid)
       \quad(\bid\in\mathcal B,\ \xi\in\{\pm1\}^{S_*},\ \beta\in\BB_\xi).
\]
Take the connected complex manifold and single meromorphic function
\[
 \begin{aligned}
 X_K&=(\word\setminus\{0\})\times\Omega\times A^M,\\
 f_K(w,\tau,y_1,\ldots,y_M)&=M^{-1}\sum_{j=1}^M P_K(w,\tau,y_j).
 \end{aligned}                                                             \tag{55}
\]
The diagonal restriction gives back $P_K$. The length is independent of the
modulus. Every component in (50) comes from this same formula by taking
the following repeated list whenever $\bid\in\mathcal B$.

\sub{Arithmetic data}
For each presentation $(\bid,\e,x)$ of $g\in G_{\mm,S}$ on the bounded
list, use every $\xi|_S=\e$ and $\beta\in\BB_\xi$. For each
$y\in x/\beta+((\beta)\bid)^{-1}/\OK$ take
\[
             \frac M{2^{|S_*|-|S|}|\BB_\xi| N((\beta)\bid)}
\]
copies. This is independent of the lift of $x$. The multiplicities are
integers summing to $M$. Use $w=1$, $\tau=1/(M N\mm)$ and this list of
points in (55). The denominator of (48) is positive at each entry. In
$\CC^\times\times(\CC/2\ZZ)\times A^M$ every marked tuple has order
exactly $2M N\mm$ since the scale does and $M N\mm$ kills all the $y$.

\sub{Why this is one law for signed moduli}
The value of (55) on the tuple is (50), hence is $V_{\mm,S,1}(g)$ by (51),
independently of the presentation or the ordering. Together (41) and (42)
give algebraicity in $K^{\rm ab}$, exact generation at the stated modulus
and the requested reciprocity as soon as the action projects to
$g\mapsto[\aaid]g$. In fact every individual value generates. The next
section fixes that finite set and action without using a chosen representative.

\topic{26}{Canonical marking and action}
Write $D_g$ for all triples $(\bid,\e,x)$ of Subsection~\ref{part:25} for $g$. These are
nonempty by Subsection~\ref{part:2}. Write $B=|\mathcal B|$ in this section only and put
\[
  R_\mm=[U:U_{\mm,S}]\,B!,\qquad
  \mathcal P_K(\mm,S)=G_{\mm,S}\times\ZZ/R_\mm\ZZ,\qquad
  \aaid*(g,j)=([\aaid]g,j).                                               \tag{56}
\]
By the count of Subsection~\ref{part:2}, $|D_g|$ divides $R_\mm$. In a fixed finite ordering
of $D_g$ use the entry of rank $[j]_{|D_g|}$ starting at zero. Let $\iota$ use
its tuple in (55), with the entries in increasing order. Every presentation is
used equally often within its class. The rank is ignored by the ideal action.

\sub{Specifying even the ordering from the embedding}
Order finite lists lexicographically and elements of $K$ by their real and
imaginary parts in the given embedding. Encode a finite set by its sorted
list. For the ideal $\bid$ use all elements in it of house at most
$2d\delta R!$. They distinguish the ideals because all contain $R!\OK$
and (1) provides such representatives of every coset. Encode signs $\e$ on
$S$ by the union of the $\BB_\xi$ with $\xi|_S=\e$. These nonempty sets
distinguish the signs. For $x\bmod L$ and $y\bmod\OK$ use the list of all
representatives of house at most $2d\delta$, nonempty by (1) as $NL\le1$.
This defines the finite orderings using no basis. A different ordering has
no effect on the field elements.

The marked tuples lie in the regular locus of \(f_K\) by positivity of the
denominator in (48). The action in (56) is a monoid action because the ray
class map is multiplicative. Equations (41), (42), and (51) give its
equivariance, exact generation, and the normal-basis assertion. The point rule
and the analytic definition use the complete finite sets specified above.
Auxiliary fields appear in the proof of character coverage. This proves
Theorem~\ref{thm:main}. The next section gives finite bounds for both the
point rule and evaluation.

\section{Effective evaluation}\label{sec:effectivity}
\topic{27}{A bounded criterion for equality of ray classes}
The rule for the points uses ideal classes directly. To make explicit
that equality of two classes does not hide a search for a generator, we give
a finite test using no supplied unit basis. Write $F=N\mm$, and let $h_0(Y)$
count nonzero integral ideals of norm at most $Y$. These ideals contain
$\lfloor Y\rfloor!\OK$, so a finite ring suffices. Put
\[
             c=2\delta,\qquad U'=2^{|S|}F h_0(c^d).
\]
For integral $I,J$ prime to $\mm$ count all $y\in\OK$ with
\[
  0<\norm y\le (NI)(NJ)c^{10d^3U'},\qquad (y/NJ)J=I,                       \tag{57}
\]
requiring also that $y/NJ$ be positive on $S$ and satisfy the required local congruences.
The parentheses on the left denote a principal fractional ideal. A positive
count is equivalent to equality of classes. The construction never returns
an individual $y$. The nontrivial part of the assertion is the bound.

\sub{Bounded logarithms of enough ray units}
Number the archimedean places temporarily, assigning weights $n_v=1$ for
real and $2$ for complex places. For any real vector $x$ with
$\sum_v n_v x_v=0$, the box with radii $c\exp(x_v)$ contains a nonzero
$\gamma\in\OK$ by Minkowski's theorem. Its absolute norm is at most $c^d$.
Since this norm is also at least 1, each coordinate satisfies
\[
                     \big|\log|\gamma|_v-x_v\big|\le d\log c .
\]
Record the ideal $J_0=(\gamma)$, the class of $\gamma$ in
$J_0/\mm J_0$ of size $F$, and its required signs. There are at most $U'$
possible records. Equal records give a ratio which is a unit, congruent to 1
and positive as required. The use of $\mm J_0$ here permits $\gamma$ to
have prime factors in common with $\mm$.

For $s+1$ places and $1\le i\le s$, take $w_i$ with the $i$-th standard
basis vector on the first $s$ coordinates and last entry $-n_i/n_{s+1}$.
Set $L=4d^2\log c$. Apply the box argument at $x=kLw_i$ for
$0\le k\le U'$. Two records agree. The unit given by their ratio has logs
within $2d\log c$ of $k_iLw_i$ for some $1\le k_i\le U'$. These log
vectors span the weighted hyperplane, by strict diagonal dominance on the
first $s$ coordinates. All have sup norm at most $2U'L+2d\log c$.

\sub{Balancing a generator}
If $I J^{-1}$ has a signed ray generator, subtract the diagonal
$\log(NI/NJ)/d$ from its log vector. Round the remainder in the real basis
just proved to exist, using zero when $s=0$. Divide by the corresponding
product of ray units. The archimedean error is at most
$(s/2)(2U'L+2d\log c)\le 10d^3U'\log c$, giving house at most
$(NI)c^{10d^3U'}$. Multiplication by $NJ\in J$ gives the integer in (57).
All bounded sets can be computed in any integral coordinates via the inverse
embedding matrix. No such coordinates or witnesses affect the returned data.
For an exact evaluation of (7) at a finite period $\ff$ use this same
calculation for the residue and sign pairs of elements of the norm shell. A witness
$\alpha\bid=\OK$ can be balanced by ray units to house at most
$(N\bid)^{-1/d}c^{10d^3U'}$ using the corresponding $U'$ with $\ff$ in
place of $\mm$. Count distinct pairs and use the common reciprocal index
from Subsection~\ref{part:3}, found by the same calculation at $\bid=\OK$.

\topic{28}{Exact evaluation of a marked value}
Take a nonzero $z$ and $\nl=(z)J^{-1}$. In (6) only periods $\ff\mid\nl$
can affect this moment. The same is true after any number of traces, since
the first coordinate is unchanged. Use the finite unit averages of (7)
from Subsection~\ref{part:27} with (11) on a finite grid in $s$. Only $k\le b N\nl$
contribute. Subsection~\ref{part:4} proves the period has exact finite conductor $\ff$.

\sub{Replacing the limit at a fixed moment}
Put $M=(B_k!)^3N\nl$. Use $M$ only locally here. Every $\lambda$ factors through the signed ray
group $G^+$ of $M\OK$ with all real places allowed. It is unramified away
from primes above $p\le B_k$ by Subsection~\ref{part:8}. At these primes $v_\pp(M)$
exceeds $2v_\pp(\ell)$, so Hensel's lemma at 1 makes each unit congruent
to 1 at that depth an $\ell$-th power. Local reciprocity and (25) give
the assertion. All remaining periods also divide $M\OK$.

Each class in $G^+$ has an integral representative of norm at most
$Y_0=(2d\delta M)^d$. Indeed start with an integral representative $J$
and use (1) on $1+MJ^{-1}$, approximating a positive diagonal of magnitude
$d\sqrt\delta M(NJ)^{-1/d}$. The resulting $x$ is totally positive and
congruent to 1 at the specified primes. Since $x\in J^{-1}$, the ideal $xJ$
has the required properties. Thus the primes $\pp\nmid M$ of norm at most
$Y_0$ generate $G^+$. Put $e_0$ equal to the factorial of the number of
integral ideals of norm at most $Y_0$. Then $|G^+|\mid e_0$.

On this finite part (26) is exactly the operator
\[
      \prod_{\pp\nmid M,\ N\pp\le Y_0}
           \left(\frac1{e_0}\sum_{j=0}^{e_0-1}
                         (Z_\pp^{-1}\Ht_\pp)^j\right).                \tag{58}
\]
The sum at a prime tests equality of the two eigenvalues by orthogonality.
Agreement on generators suffices, and all primes in (58) are tested at
this order. On moments the trace takes the same lattice index on the larger
lattice. Thus the calculation uses only ground finite operations and (17).
Its size is enormous. It is a means of verifying explicitness.

\sub{Completing the finite calculation}
In (38) take $j!$ divisible by $e_0$ and larger than 1, for example
$j=e_0+1$. Then both powers at a ramified character vanish, and the
unramified ones give exactly the required difference. Formula (39) retains
one term at the content. For a marked tuple (49) reduces (48) to this
calculation with $z=F$, $t=Fy$. Thus no numerical extrapolation from
$\sigma>1$ or from the theta series is required.

The logarithms and exponential in (17) use the specified branch. If an
algebraic description at 1 is desired, (18) expresses each frequency by
specified fractional powers of explicit algebraic numbers close to 1 and
the bit factor. This is a finite radical expression. No auxiliary extension
is chosen in order to evaluate it.
\section{Analytic functional equations and continuation}\label{sec:continuation}
\topic{29}{The slope formula and linear traces}
There is a second analytic law. It imposes a genuine equation on the same
heat series used in (48), with no specialization or continuation. In this
section $\Lambda=J\oplus L$ as before, with $I=LJ^{-1}$. Allow the heat form
$\tau B$ to vary over the tube of symmetric forms $C$ with positive definite
real part. Put
\[
   \Phi_{J,\bid}(w,C,X)=
         \sum_{h\in\Lambda} W_\Lambda(h)e^{-C[h]}X(h).                      \tag{59}
\]
It is holomorphic by the same bounds. It is defined directly by using $C$
for $\tau B$ throughout (14), (26), (38), (39). In particular
$H^*(w,\tau,X)=\Phi_{J,\bid}(w,\tau B,X)$.

\sub{The unifying identity for a coefficient}
For $0\ne z\in J$ and $t\in L$ one has
\[
   \boxed{\displaystyle
      W_\Lambda(z,t)= W_{J\bid,S_*,\operatorname{sgn}(z)}
                                 (t/z\bmod I).}                           \tag{60}
\]
Indeed the annihilator of the slope is $(z)J^{-1}/\dd$ from Subsection~\ref{part:17}.
A positive lift $\alpha$ of $t$ modulo $\mm\dd L=zI$ in (40) gives
$\alpha/z$ of the stated signs. Its ideal in (4) is
$(\alpha/z)\mm J\bid=(\alpha)\bid/\dd$. This proves the identity for
every fractional lattice. For $z=0$ the coefficient is always zero.

\sub{Finite linear substitutions on the analytic function}
For a full-rank linear injection $D:\Lambda\to\Lambda'$ with finite index
define the trace
\[
 (\Aff_D\Phi')(w,C,X)=
       \av_{Y\circ D=X}\Phi'(w,C\circ D^{-1},Y),\qquad
            (C\circ D^{-1})[v]=C[D^{-1}v].                                \tag{61}
\]
In the form use the real linear extension of $D$. The change of form
stays in the tube. The normalized sum on Laurent tori retains exactly the
indices $Dh$ and restores their weights to $e^{-C[h]}X(h)$. Thus it acts
by $W'(Dh)$ at $h$. For a second injection $E$ the successive traces are
$\Aff_D\Aff_E=\Aff_{ED}$. All transformations use finite isogenies and
linear changes of the analytic variables.

\topic{30}{Functional equations for ideals}
Write $D_u(z,t)=(z,t+uz)$. For every integral $\aaid\ne0$,
\[
 \boxed{\displaystyle
 \Phi_{J,\bid}=
       \av_{u\in I/\aaid I}\Aff_{D_u}\Phi_{\aaid^{-1}J,\bid}.}             \tag{62}
\]
Here $D_u$ maps $\Lambda$ into $\aaid^{-1}J\oplus L$ with index $N\aaid$.
A lift of $u$ does not affect the summand by (60). Indeed the right side
has at $(z,t)$, $z\ne0$, the mean of the values of the same signs over the
points $t/z+u$ modulo $\aaid I$. These are precisely the fibre over
$t/z\bmod I$. Equation (43) proves (62). The zero slice agrees. Under
composition with $\mathfrak c$ the new increments run over
$\aaid I/\mathfrak c\aaid I$. Their sums with the first increments run
once over $I/\mathfrak c\aaid I$.

\sub{Endomorphisms of a single Laurent torus}
For any $0\ne a\in\OK$, using $\aaid=(a)$ and scaling the first coordinate
by $a$ in (62) gives
\[
 \Phi_{J,\bid}=\av_{u\in I/aI}\Aff_{\left(\begin{smallmatrix}a&0\\u&1\end{smallmatrix}\right)}
                           \Phi_{J,\bid}.                                 \tag{63}
\]
In (60) changing $z$ to $az$ changes both the slope and the signs. When
multiplying the signed lift by $a$, the signs return to those of $z$, even
at negative real embeddings. Thus (63) needs no positivity hypothesis.

For general $\aaid$, let $\Ht_\aaid$ on (59) again mean trace from
$J\oplus\aaid^{-1}L$ to $J\oplus L$ in the Laurent variables. Set $n=N\aaid$.
Then, entirely on the original torus,
\[
 \boxed{\displaystyle
 (\Ht_\aaid\Phi)_{J,\bid}
      =\av_{u\in\aaid^{-1}I/I}\Aff_{nD_u}\Phi_{J,\bid}.}                    \tag{64}
\]
Indeed (62) on the enlarged last lattice, followed by restriction, uses the
series for $\aaid^{-1}\Lambda$ at $(z,t+uz)$. Multiplying both indices by
$n$ gives integral lattice indices since $n\in\aaid$. This preserves their
ratio, signs and product $J\bid$ in (60). The identity includes repeated,
nonprincipal and ramified factors. To iterate (64) keep track of the
target lattice as in (52).

\topic{31}{Recovery from the base lattice}
Even when $J\bid$ is nonprincipal, (59) is a finite trace of the single
function $\Phi_{\OK,\OK}$. Let $m$ be a positive integer in $I$ and $r$
a positive integer clearing both $J,L$ into $\OK$. For example take $m$
to be the order of $(I+\OK)/I$, and $r$ the product of the orders of
$(J+\OK)/\OK$ and $(L+\OK)/\OK$. Both formulas include the case of a
trivial quotient, of order 1. Then
\[
 \Phi_{J,\bid}=
       \av_{v\in I/m\OK}
          \Aff_{\left(\begin{smallmatrix}rm&0\\rv&r\end{smallmatrix}\right)}
                                          \Phi_{\OK,\OK}.                 \tag{65}
\]
The image of $(z,t)$ is integral because $vJ\subseteq L$. For $z\ne0$ its
slope is $(t/z+v)/m$ with the same signs. The average gives precisely (43)
for $(m)J\bid$ and then multiplication by $m$ returns (60). This is also
the proof that the displayed representatives of $v$ are immaterial.
Thus (62)--(65) are equations on analytic functions of a fixed number of
variables. The scalar construction (48) uses just a restriction of (59)
and the operations (45) and (48).

\sub{The value and the general analytic operation agree}
For $\Lambda=\OK^2$ and $z=F>0$, $t=Fx\in\OK$, the coefficient of (64)
without its heat factor is
\[
     \av_{u\in\aaid^{-1}/\OK} P_K(w,1/(nF),x+u).
\]
The equality uses (46)--(49), including $nFu\in\OK$. The class is moved
by (5), so for ideals prime to $\an x$ this is exactly the action in (A)
on the positive component. Equations (50)--(51) give the other signs.
Thus the linear substitutions specialize to reciprocity at the marked arguments.

\topic{32}{Simultaneous Frobenius by analytic continuation}
The linear isogenies also agree with continuation in the scalar $w$. For
any finite selection of orders and inputs consider all their frequencies.
Write $i=(k,\text{input},x)$ and
\[
        A_i(w)=A_w(\zeta_\ell^x)=\prod_c(1+wc)^{e_{i,c}} .
\]
Here $c$ comes from (17)--(18), the nonnegative exponents have denominator
dividing $\ell$, zero slopes are omitted and coincident slopes are combined.
The punctures $-1/c$ for the entire expression are locally finite by Subsection~\ref{part:7}.
Use the extended germ at zero, or transport the loops to 1 along the path
in Subsection~\ref{part:6}. We use continuation in the larger punctured plane.

Put $M=\operatorname{lcm}\{\ell\}$ for the finite collection and take a
common included $\pp$ of norm $Q$. Define $z_i=Z_\pp(\zeta_\ell^x)$.
Integer windings $d_c$ based at zero multiply $A_i$ by
$m_i=\exp(2\pi i\sum_c e_{i,c}d_c)$. Such windings can be realized on
any finite set by circles with retraced joining paths. By duality on
finite groups, $z$ is an attainable vector of phases if and only if
\[
   \sum_i a_i e_{i,c}\in\ZZ\quad\text{for every }c
        \quad\Longrightarrow\quad\prod_i z_i^{a_i}=1
                   \qquad(a_i\in\ZZ).                                     \tag{66}
\]
Indeed any missing vector would be detected by a character of the quotient
of $\mu_M^{\{i\}}$ by the winding image, where $\mu_M$ denotes the group of $M$-th roots of unity.

\sub{Proof of compatibility}
Write $b_c=\sum_i a_i e_{i,c}$ for a relation in (66). On the fixed path
to 1 the same slope always uses the same logarithm. Thus
$R=\prod_i A_i(1)^{a_i}=\prod_c(1+c)^{b_c}$ belongs to $K(\zeta_M)$.
For the proof let $\tau$ be arithmetic Frobenius there above $\pp$.
It sends $\zeta_M$ to $\zeta_M^Q$ by reduction of prime-to-$p$ roots of
unity. Put $i^-=(k,\text{input},Q^{-1}x)$. The slopes for these indices are permuted
by $\tau^{-1}$ with the same exponents, since replacing $x,v$ by
$Q^{-1}x,Q^{-1}v$ preserves (18), and parity is unchanged. Hence
$\prod_i A_{i^-}(1)^{a_i}=\tau^{-1}R$. This applies $\tau$ only to integer
powers, without any lift to the radicals.

By (22) the quotient $A_{i^-}(1)^Q/A_i(1)$ is
$V_Q(\zeta_\ell^{Q^{-1}x})$, which reduces to $\bar z_i$. All factors
$1+c$ are units there by the unit calculation of Subsection~\ref{part:8}. Hence
\[
       \prod_i\bar z_i^{a_i}=\overline{(\tau^{-1}R)^Q/R}=1 .
\]
Reduction is injective on $\mu_M$, proving (66) even if distinct slopes
coincide after reduction. Thus a single loop realizes all these prime
actions simultaneously. No global Artin symbol was used.

\sub{Normal continuation}
All returned factors have changed by phases of absolute value one. The
absolute bounds of Subsections~\ref{part:7}, \ref{part:10}, \ref{part:16} and \ref{part:17} persist on compact paths avoiding
the punctures, independently of windings. They also persist through (45),
(48) and (59). Thus this calculation applies to analytic germs and to the
meromorphic quotients where they are regular.
\topic{33}{The profinite action}
For $c\in\cc$ choose integral ideals $\aaid_j$ representing its classes
modulo $j!\OK$ with all real places, hence prime to $j!\OK$. These exist
by ground approximation. On every heat component,
\[
                  \mathcal U_c\Phi=\lim_{j\to\infty}\Ht_{\aaid_j}\Phi        \tag{67}
\]
exists locally uniformly and is independent of the representatives.
At a fixed nonzero $z$, eventually $\aaid_j$ is prime to $(z)J^{-1}$ and
represents $c$ there. The content stays fixed, and (40) multiplies the
class by $[\aaid_j]$. Thus each mode acquires precisely $\chi(c)$. For all
$j$, the bound by a constant times $(N((z)J^{-1}))^2$ persists since the
residual ideal still divides $(z)J^{-1}$. Gaussian domination proves the
assertion. Formula (64) expresses every approximant on one torus.

\sub{Exactly one continuation on any finite list}
On a given finite list of orders, take a common signed level containing their
characters' conductors and divisible by all the omitted primes in Subsection~\ref{part:8}.
Represent $c$ by an integral ideal prime to that level. Compose the loops of
Subsection~\ref{part:32} for its prime factors. Equation (25) makes the phase at each
$i=(k,\text{input},x)$ exactly $\chi_i(c)$, where $\chi_i=\lambda^x$.
Increasing the list and using the same bounds gives (67) in the closure
of the orbit under continuation. In particular no limit of loops is needed
for a finite collection of marked values. Only finitely many orders survive
in (27) at their moduli.

The phase description passes through (45), (48), (50) and (55) by normal
convergence. On every torsion point at sufficient scale it gives
$V_{\mm,S,w}(c_\mm g)$, writing $c_\mm$ for the projected class with the
specified signs. At $w=1$ this agrees with (41). Thus one can recover the
action either by (52) or by continuation with the specified finite phases.

\sub{Composition and faithfulness}
All these limiting actions multiply the same retained summands by constant
phases. They compose by multiplication in $\cc$. Identities (43) and
(60)--(65) persist after continuation since their proofs are linear in the
mode coefficients. The action is faithful by (42) and the occurrence of
every class. The full tower action uses the closure of the continuation orbit.
\topic{34}{An analytic characterization of arithmetic returns}
There is an intrinsic test on the analytic function (59). Let $\Psi$ be a
return of $\Phi_{\OK,\OK}$ to $w=0$ by continuation, or a limit of returns
as holomorphic germs. Recover all its components by (65). Write
$[z,t]\Psi$ for the Laurent coefficient at $(z,t)$ with its heat factor
removed, in the component $\OK,\OK$ at $w=0$. For $F\ge1$ and
$(\aaid,(F))=1$ put
\[
 Y_{F,\aaid}(\Psi)=
    \lim_{j\to\infty}[F,1]\ \Ht_\aaid
       \prod_{\pp^e\parallel(F)}
       \left(1-\frac{\Ht_\pp^{\,j!+e}-\Ht_\pp^{\,j!+e-1}}{Q-1}\right)\Psi .
                                                                            \tag{68}
\]
These traces compose on the recovered family. The functional uses ordinary
Laurent coefficients, finite isogenies and prime powers. Define
\[
                  \mathcal N(\Psi)=\sup_{F,\aaid}|Y_{F,\aaid}(\Psi)|.
\]
\textbf{Assertion.} The returns in the closure for which
$\mathcal N(\Psi)=\mathcal N(\Phi_{\OK,\OK})$ are exactly the arithmetic
returns $(\mathcal U_c\Phi)_{\OK,\OK}$ of (67). It is expressed in terms of the analytic germ.

\sub{Proof of the coefficient formula}
Take the phases $m_i$ of the windings of Subsection~\ref{part:32} on retained terms.
For a limit one can take a subsequence with all phases converging, since
they lie in a countable product of finite sets. Conversely phase convergence
gives convergence of germs by the uniform bounds. Write $u_i>0$ for each
individual weight in (27), including the input probability and $1/\ell$,
before summing, omitting zero weights. Then $\sum_i u_i\le1/h_K$.

On $[F,1]$ the starting content is trivial. Applying $\Ht_\pp^{j!+e}$
removes the whole $\pp^e$ from the residual ideal, with class multiplied
by $[\pp]^{j!}$ at the reduced level. The other exponent gives
$[\pp]^{j!-1}$. Distinct primes act independently. In the expanded product
a removed prime leaves only unramified characters, and the two class factors
eventually give 1 and $\chi_i(\pp)^{-1}$. The subtraction thus removes
$B_\pp(\chi_i)-1$ exactly. All $A_i(0)=1$. We obtain
\[
        Y_{F,\aaid}(\Psi)=
             \sum_{\ff_{\chi_i}\mid(F)}u_i m_i\chi_i(\aaid).               \tag{69}
\]

\topic{35}{Rigidity of returns and a boundary singularity}
Put $U_0=\sum_i u_i$. Formula (69) bounds the supremum by $U_0$, and
$F=j!,\ \aaid=\OK$ attains it in the limit on the initial germ. On a
return with phases $\chi_i(c)$ use ideals representing the inverse of $c$
at these levels. This gives the same supremum.

Conversely if $|Y_{F,\aaid}|\to U_0$ along a sequence, the term $x=0$
of any fixed input at $k=1$ gives an always present positive summand $u$,
because its phase and character are trivial. Thus
$|Y_{F,\aaid}-u|\le U_0-u$, forcing $Y_{F,\aaid}\to U_0$. Every fixed
summand is eventually present and $m_i\chi_i(\aaid)=1$ eventually, since
any omission or nontrivial phase costs a fixed positive real deficit.
For every finite list the inverse of such an ideal in the common conductor
quotient therefore realizes the prescribed phases. The projections from
$\cc$ are surjective. Compactness gives a simultaneous $c$, and Subsection~\ref{part:33}
gives the asserted return as a germ. It determines $c$ uniquely by
faithfulness and continuation of equal germs. This proves the assertion.

\sub{The boundary is genuine}
Consider (48) on the line $w=1,\ x=\tau\cdot1$ near $\tau=0$.
For $\tau=1/F$ this gives $V_{(F),S_*,1}(1)$, as $1/F$ is a positive
lift for the identity class. Along rational primes $q\to\infty$, these
values tend to $V_{\OK,S_*,1}(1)$. Indeed at most $d$ prime factors lie
over $q$, their multipliers in (37) tend uniformly to 1 and the tail in
(27) is absolutely summable. For $F=pq$ with a fixed prime $p$ and
$q\to\infty$, the same argument gives $V_{(p),S_*,1}(1)$.

Choose $p$ with $p-1>d\,h_K 2^{r_1}$. The latter field contains
$K(\zeta_p)$, since ideal norms give cyclotomic Frobenius and positive
ray generators modulo $p$ have norm congruent to 1 there. Thus its degree
over $K$ exceeds that of the first field by (2). The limits differ by (42).

A meromorphic extension near the center would give a meromorphic
one-variable germ on the line. Indeed write it as $g/h$ and take a
transverse derivative of least order for which the derivative of $h$ is
not identically zero on the line. Differentiating $g=hP_K$ on the regular
part gives the desired quotient on the line, because all lower derivatives
of $h$ vanish there. Two different finite cluster limits are impossible.

\section{Theta multiplication and the denominator ideal}\label{sec:periods}

The construction above gives reciprocity by a trace that rescales the
parameter \(\tau\). We give a second realization in which the period
used to read the value stays fixed throughout the ideal action.

\subsection{A pair of theta functions}\label{sec:theta-pair}

Write \(V=K\otimes_{\mathbb Q}\mathbb R\) and
\(V_{\mathbb C}=K\otimes_{\mathbb Q}\mathbb C\). For a nonzero fractional
ideal \(J\), put
\[
 \mathcal A_J=\operatorname{Hom}_{\mathbb Z}(J,\mathbb C^\times)
         \times (V_{\mathbb C}/J^{-1}),\qquad p=(\xi,x).
\]
For a nonzero integral ideal \(\mathfrak a\), the isogeny
\[
 \rho_{\mathfrak a}:\mathcal A_J\longrightarrow\mathcal A_{\mathfrak aJ},
 \qquad
 (\xi,x)\longmapsto
   \bigl(\xi|_{\mathfrak aJ},\,x\bmod(\mathfrak aJ)^{-1}\bigr)
\tag{70}
\]
has kernel
\(\widehat{J/\mathfrak aJ}\times((\mathfrak aJ)^{-1}/J^{-1})\), of
order \((N\mathfrak a)^2\). Here a hat on a finite additive group denotes
its complex character group. Let \(T_{\mathfrak a}\) denote the normalized
mean over the fibres of (70). The means compose on the successive
quotients.

Let \(C\) be a complex symmetric form on \(V_{\mathbb C}\), let \(z\) lie
in the upper half-plane, and lift \(x\) locally to \(V_{\mathbb C}\). Put
\[
 Q_{C,z,x}[u,v]=C[u]-2\pi i z B_0[v-xu].
\tag{71}
\]
Require \(\Re Q_{C,z,x}\) to be positive definite on \(V\oplus V\).
A change of lift acts by a real shear, so the requirement descends.
For \(x=x_0+i x_1\), minimization in the real variable \(v\) gives the
equivalent inequality
\[
 \Re C[u]>\frac{2\pi |z|^2}{\Im z}B_0[x_1u]\qquad(0\ne u\in V).
\]
In particular the domain is open and connected. One can first contract
\(x_1\) to zero and then move in the remaining product of connected
domains.

Let \(\Lambda=J\oplus\mathcal O_K\), and let \(\Lambda^+\) consist of
\((u,v)\in\Lambda\) with \(u\ne0\) and \(u\) positive at every real place.
For a form \(Q\) in the positive tube and a Laurent character \(X\), put
\[
 \theta_J(Q,X)=\sum_{k\in\Lambda^+} e^{-Q[k]}X(k).
\]
Take \(Q=Q_{C,z,x}\) from (71). We allow a translation \(b\in V_{\mathbb C}\)
in the heat kernel through the Laurent character
\[
 X_b(u,v)=\xi(u)\exp\bigl(-4\pi i z B_0(v-xu,b)\bigr).
\]
Define the unweighted and weighted functions by
\begin{align*}
 D_J(C,z,p;b)&=e^{2\pi i zB_0[b]}\theta_J(Q,X_b),\\
 N_J(w,C,z,p;b)&=e^{2\pi i zB_0[b]}
       \int_{\widehat\Lambda}
          \theta_J(Q/2,\eta^{-1})
          \Phi_{J,\mathcal O_K}(w,Q/2,\eta X_b)\,d\eta .
 \tag{72}
\end{align*}
In (72), \(\widehat\Lambda\) is the unitary dual with Haar probability and
\(\Phi\) is the heat function (59) defined by the prime operations above.
The positive quadratic term dominates the linear term from \(b\) and
the polynomial coefficient bound of Subsections~\ref{part:16}--\ref{part:17}.
This gives normal convergence with derivatives on compact sets.

Integration against the unitary dual keeps equal lattice indices. By
(60), the summand of \(N_J\) at \((u,v)\in\Lambda^+\) is
\[
 W_{J,S_*,+}(v/u\bmod J^{-1})\,
 e^{-C[u]+2\pi i z B_0[v-xu-b]}\,\xi(u).
\tag{73}
\]
The summands of \(D_J\) use weight \(1\). A change of lift
\(x\mapsto x+r\), for \(r\in J^{-1}\), is canceled by
\(v\mapsto v+ru\). The weight in (73) is invariant under that change.
Thus both functions descend to the stated tori.

\subsection{Multiplication before specialization}\label{sec:theta-mult}

For either \(Z=N\) or \(Z=D\) the analytic identities are
\begin{align*}
 (T_{\mathfrak a} Z_J)(C,z,\rho_{\mathfrak a}p;b)
    &=Z_{\mathfrak aJ}(C,z,\rho_{\mathfrak a}p;b),\\
 Z_{\beta J}(C,z,\xi',x;b)
    &=Z_J(C\circ\beta,z,\xi'\circ\beta,\beta x;b)
       \qquad(\beta\in K^\times,\ \beta\gg0).
 \tag{74}
\end{align*}
Here \(w\) is left fixed, and \((C\circ\beta)[u]=C[\beta u]\).
For the first identity the average over the dual of
\(J/\mathfrak aJ\) forces \(u\in\mathfrak aJ\). On this lattice the shift
\(x\mapsto x+r\), for \(r\in(\mathfrak aJ)^{-1}/J^{-1}\), allows
reindexing by \(v\mapsto v+ru\). The resulting Gaussian is fixed and the
arithmetic weight is averaged over the slopes \(v/u+r\).
Equation (43) gives exactly the weight on \(\mathcal A_{\mathfrak aJ}\).
For the second identity write \(u=\beta u'\). The slope is carried
from \(\mathcal A_{\beta J}\) to \(\mathcal A_J\) by multiplication by
\(\beta\). Multiplying a positive lift by \(\beta\) preserves the ideal
class in (4). This also proves (74) in every archimedean signature.

For \(0\ll a\in\mathcal O_K\) the two identities give, on one fixed
torus,
\[
 \frac1{|N_{K/\mathbb Q}a|^2}
    \sum_{q\in\mathcal A_J[(a)]}Z_J(C,z,p+q;b)
 =Z_J(C\circ a,z,ap;b).
\tag{75}
\]
On the first coordinate of the torus, \(a\) acts by precomposition.

\subsection{The period criterion}\label{sec:period-criterion}

\begin{proposition}\label{prop:period}
Fix a real positive definite form \(C\). For \(x\in V/J^{-1}\), the
function \(z\mapsto D_J(C,z,1,x;0)\) has a nonzero real period if and
only if \(x\in K/J^{-1}\). At such \(x\), its constant term as a
function of the character \(\xi\) recovers the annihilator ideal of
\(x\). The ratio of weighted and unweighted constant terms at
\(w=1,\xi=1\) generates the ray class field with all real places retained.
\end{proposition}

\begin{proof}
If \(x\in K/J^{-1}\), choose a positive integer \(M\) with
\(MxJ\subseteq\mathcal O_K\). Every energy
\(B_0[v-xu]\) lies in \(M^{-2}\mathbb Z_{\ge0}\), so \(M^2\) is a period.
Conversely, let \(h\ne0\) be a real period. At \(z=i\) the coefficients
are positive. Equality of real parts at \(i+h\) and \(i\) forces
\[
             h B_0[v-xu]\in\mathbb Z
             \qquad ((u,v)\in\Lambda^+).
\tag{76}
\]
Indeed each real part is multiplied by a cosine at most \(1\), and the
series converges absolutely. Fix an allowed \(u\). Substituting
\(v=b,-b,0\) in (76) gives \(2h B_0[b]\in\mathbb Z\) and
\(4h B_0(b,xu)\in\mathbb Z\) for every \(b\in\mathcal O_K\). Taking
\(b\ne0\) in the first relation shows \(h\in\mathbb Q\).
Nondegeneracy of the rational bilinear form on \(K\) then gives
\(xu\in K\) and \(x\in K\).

The limit at \(z=it\) as \(t\to+\infty\) retains the zero-energy
indices \(v=xu\), by dominated convergence. If \(x\) has annihilator
\(\mathfrak m\), these indices are exactly the pairs with
\(0\ne u\in\mathfrak mJ\) positive at every real place and \(v=xu\).
Thus the two constant terms are
\[
 \begin{split}
 D_J^0(C,\xi,x)&=\sum_{\substack{0\ne u\in\mathfrak mJ\\u\gg0}}
                      e^{-C[u]}\xi(u),\\
 N_J^0(w,C,\xi,x)&=W_{J,S_*,+}(x)\,D_J^0(C,\xi,x).
 \end{split}
\tag{77}
\]
The positive elements of \(\mathfrak mJ\) generate its additive lattice.
For any element of this lattice, add a sufficiently large positive
integer in \(\mathfrak mJ\) and write it as the difference of two
positive elements. It follows from (77) that the stabilizer of
\(D_J^0\) under unitary translations of \(\xi\) is precisely
\(\widehat{J/\mathfrak mJ}\). The annihilator of this finite
\(\mathcal O_K\)-module is \(\mathfrak m\).
At \(\xi=1\) the denominator is positive, and (42) applies to the ratio
at \(w=1\).
\end{proof}

\subsection{Interior period integrals and ideal action}

For \(Z=N,D\) define
\[
 I_hZ_J(C,z,p;b)=\int_0^1 Z_J(C,z+rh,p;b)\,dr,\qquad
 P_J=\frac{I_hN_J}{I_hD_J},\qquad B_J=I_hD_J .
\tag{78}
\]
Take \(h\in\mathbb C\) such that both endpoints satisfy (71) and lie in
the upper half-plane. Convexity along the segment ensures the same
conditions throughout. Contraction of \(h\) to zero, followed by the
contraction used for (71), gives a connected domain. The integrals are
holomorphic and their ratio is meromorphic. At \(b=0\), if \(h>0\) is
any real period in (76), the integrals give the constant terms (77).
This realizes the value at an interior point.

The two identities (74) pass through the integral. In particular
\(T_{\mathfrak a} B_J=B_{\mathfrak aJ}\). Thus the analytic operator
\[
 \mathcal H_{\mathfrak a}G
     = B_{\mathfrak aJ}^{-1} T_{\mathfrak a}(B_JG)
 \quad\text{satisfies}\quad
 \mathcal H_{\mathfrak a}P_J=P_{\mathfrak aJ}.
\tag{79}
\]
It preserves constants and composes on successive quotient tori.
The formula uses the holomorphic product \(B_JP_J=I_hN_J\) across
zeros of individual lift denominators.

At a torsion argument \(x\) with \(\xi=1,b=0\), a period \(h\) for
\(J\) works on the target, since \(\mathfrak aJ\subseteq J\).
Let \(\mathfrak d=\gcd(\mathfrak a,\mathfrak m)\) and
\(g=g_J(x,+;S_*)\). By (5) and (77), the target value at \(w=1\) is
\[
  V_{\mathfrak m/\mathfrak d,S_*,1}
       \bigl([\mathfrak a/\mathfrak d]\,\overline g\bigr).
\tag{80}
\]
When \(\mathfrak d=\mathcal O_K\), (41) identifies (80) with arithmetic
Frobenius on \(P_J\). At a common prime it gives the indicated
reduced-modulus value.

\subsection{One scalar for all signed moduli}\label{sec:theta-signed}

Take the finite list of all integral ideals of norm at most
\((2d\delta)^d\). It contains an ideal in every narrow class by applying
(1) in an inverse ideal class and targeting a positive diagonal.
Write \(b_H\) for the number of listed ideals in narrow class \(H\) and
\(\lambda=\operatorname{lcm}_H b_H\). Apply the ordering of Subsection~\ref{part:26} with the present norm bound.
Label by \(i=(H,k)\), \(0\le k<\lambda\), the
ideal \(J_i\) of rank \(k\bmod b_H\). Every narrow class thus has
\(\lambda\) slots. Multiplication by any integral ideal \(\mathfrak a\)
induces the permutation
\[
 \pi_{\mathfrak a}(H,k)=([\mathfrak a]^+H,k),
 \qquad
 \mathfrak aJ_i=(\beta_i)J_{\pi_{\mathfrak a}i},
 \quad \beta_i\gg0.
\tag{81}
\]
Here \([\mathfrak a]^+\) denotes the narrow class. Subsection~\ref{part:27}
gives a finite bound for positive generators in (81), by using the
trivial finite modulus and retaining all real places. Identity (74)
makes the transformation independent of the positive generator; all
admissible generators give the same identity on the functions.

Let \(q=2^{|S_*|}\) and take \(q\) columns of arguments
\((C_{ij},p_{ij},b_{ij})\) for the fixed list of slots, with common
\(w,z,h\). Impose the endpoint condition of (78) at all slots.
The resulting domain is connected by the contractions used above.
With the \(j\)-th column set
\[
 A_j=\sum_i I_hN_{J_i},\qquad B_j=\sum_i I_hD_{J_i},\qquad
 \mathcal F_K=\frac1q\sum_{j=1}^q\frac{A_j}{B_j},
 \qquad B=\prod_{j=1}^q B_j .
\tag{82}
\]
The initial functions for each slot are obtained from (59) and (72)
by the finite traces already described, and the number of slots is
independent of the modulus. On the product of the tori let \(T\) be
the mean over the full ideal-torsion kernel. Let \(d_{\mathfrak a}\)
send slot \(i,j\) to \(\pi_{\mathfrak a}i,j\) by
\[
  (C,\xi,x,b)\longmapsto
       (C\circ\beta_i,\,(\xi|_{\mathfrak aJ_i})\circ\beta_i,\,\beta_i x,\,b).
\]
The target with source variables is understood as the image under the
product quotient, and \(w,z,h\) stay fixed. By (74) we have
\[
       \frac{T(B\mathcal F_K)}{T B}=\mathcal F_K\circ d_{\mathfrak a},
                       \qquad T B=B\circ d_{\mathfrak a}.
\tag{83}
\]
Indeed \(B\mathcal F_K=q^{-1}\sum_j A_j\prod_{k\ne j}B_k\), and
the independent fibre means factor across columns. The transformed
denominators compose with the ideal maps. The unit ambiguity in
(81) disappears by applying (74) to a positive unit.

For a signed modulus \((\mathfrak m,S)\), set \(w=1\), \(z=i\),
\(h=(2N\mathfrak m)^2\), \(C_{ij}=B_0\) and \(\xi_{ij}=1\).
For a class \(g\in G_{\mathfrak m,S}\), use every ordered \(q\)-tuple
\((g_j)\) of full-sign lifts of \(g\) in which each lift occurs equally
often. Its fibre size divides \(2^{|S_*|-|S|}\), by the sign exact
sequence. In column \(j\) use every rank among presentations
\((i,x)\) with \(x\) of annihilator \(\mathfrak m\) and
\(g_{J_i}(x,+;S_*)=g_j\). Their number is
\(\lambda[U^+:U_{\mathfrak m,S_*}]\), where \(U^+\) consists of the
totally positive units. Indeed the allowed \(J_i\) have the narrow
class of \(\mathfrak c\mathfrak m^{-1}\), for any ideal
\(\mathfrak c\) in \(g_j\). There are \(\lambda\) such slots. The
presentations in each slot form a single orbit under positive units,
with stabilizer \(U_{\mathfrak m,S_*}\) by (3)--(4).

Set \((x_{ij},b_{ij})=(x,0)\) at the chosen slot of each column, and
\((x_{i'j},b_{i'j})=(0,1/2)\) at all other slots. At an inactive slot
\(4B_0[v-1/2]\) is a positive integer for every \(v\in\mathcal O_K\),
so both period integrals vanish, also after the transformations
\(d_{\mathfrak a}\). At the active slot the chosen period suffices
because \((N\mathfrak m)xJ_i\subseteq\mathcal O_K\).
Its denominator is positive, including after pullback of \(C\).
Thus all marked tuples and their ideal transforms are regular points
of (82).

Each active column reads \(V_{\mathfrak m,S_*,1}(g_j)\).
Averaging the columns keeps exactly the characters that descend to
\(G_{\mathfrak m,S}\). If the level drops to \(\mathfrak m/\mathfrak d\),
the sign fibres project uniformly onto the sign fibres at the lower
level, since the same omitted real sign factors generate both
kernels. Equations (77), (80), and (83) therefore give
\[
 \mathcal F_K(p)=V_{\mathfrak m,S,1}(g),\qquad
 \frac{T(B\mathcal F_K)}{T B}(p)=
 V_{\mathfrak m/\mathfrak d,S,1}
           \bigl([\mathfrak a/\mathfrak d]\,\overline g\bigr).
\tag{84}
\]
At coprime ideals the action on the finite marked set multiplies
\(g\) and all \(g_j\) by the corresponding ideal classes and retains
the ranks. By (41) and (42), the value in (84) gives the Artin action
on the exact signed ray class field. This completes the period
realization with one scalar and one analytic ideal law.

\appendix
\section{Rigidity of the circular addition law}\label{sec:rigidity}
This supplementary lemma concerns the first term of (17). In each complex
circular algebra of length $l$ let $D_l$ be a holomorphic germ on units near
1, fixing 1, with $D_l(U)(1)=1$. Write $u_\xi=U(\xi)$ on $\mu_l$. Assume
the following conditions, satisfied by $D_l^0=\exp(C_l\log U)$ by (18)--(19).
Use $C_1=0$ and $\Psi^a V(T)=V(T^a)$.

\begin{itemize}\setlength\itemsep{1pt}\setlength\parskip{1pt}
\item With $D_x=D_l(U)(\zeta_l^x)$, the quotient $J_{xy}=D_xD_y/D_{x+y}$
is polynomial in the input. Require $N_x=D_xD_{-x}=\prod_{\xi^x\ne1}u_\xi$,
the determinant on the ideal generated by $T^{\gcd(x,l)}-1$.
\item $D_l$ commutes with all unit substitutions $\Psi^a$. For $n\mid l$ and
$q=l/n$, extending $U$ on $\mu_n$ by 1 off it gives an input $V$ with
$D_l(V)=\Psi^q D_n(U)$.
\item For $U$ supported as a variation of 1 only on primitive $n$-th roots,
take $V(\xi)=U(\xi^q)$ on primitive $l$-th roots and 1 elsewhere. Require
$D_l(V)|_{\mu_n}=D_n(U)^{\eph(l)/\eph(n)}$, using Euler's integer totient.
\end{itemize}

\textbf{Conclusion.} $D_l=\Psi^{c_l}D_l^0$ for compatible units $c_l\bmod l$.
Indeed
\[
 J_{xy}J_{-x,-y}N_{x+y}=N_x N_y,\qquad \prod_{y\bmod l}J_{xy}=D_x^l .
\]
The input coordinates are independent. Unique factorization and normalization
make each $J_{xy}$ a monomial with nonnegative exponents and multiplier 1.
Taking the normalized $l$-th root gives $D_x=\prod_\xi u_\xi^{h_\xi(x)}$.
For a root of order $n$ its exponent $h\ge0$ satisfies
\[
 h(x)+h(y)-h(x+y)\in\ZZ_{\ge0},\qquad h(x)+h(-x)=\mathbf1_{n\nmid x}.
\]
Subadditivity gives $h(x)\le(l-1)h(-x)$, so $h<1$. Modulo 1 it is a
homomorphism with kernel the multiples of $n$. Thus at $\xi=\zeta_n$ it
is $[xc_n]_n/n$ for $n>1$, independent of $l$ by extension. At
$\xi=\zeta_n^v$ it is $[xc_nv^{-1}]_n/n$ by covariance. Varying only
$u_{\zeta_n}$ in the last condition and evaluating at $\zeta_n$ gives
$[c_l]_n=[c_n]_n$ by logarithmic differentiation, since the primitive
lifts occur equally often. This proves the conclusion.

For even $l=\ell$ both sign terms are fixed under unit substitution.
Equations (20), (22), (24) and the product in (26) undergo the same
substitution. The constant circular coefficient is unchanged. The scalar
is identical even before taking the zeta limit.

\section*{Acknowledgments}

The authors acknowledge the use of OpenAI's ChatGPT for assistance with exploratory derivations, checking arguments, and preparation of the manuscript.

\end{document}